%% file: generalized-hall-paige-all-groups-v1.1.0/main.tex
\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1.04in,headheight=16pt]{geometry}
\IfFileExists{glyphtounicode.tex}{\input{glyphtounicode}\pdfgentounicode=1}{}
\usepackage{amsmath,amsthm,amssymb,microtype,xcolor,fancyhdr,booktabs}
\definecolor{pine}{RGB}{10,89,84}
\usepackage[colorlinks,allcolors=pine,pdftitle={A proof of the generalized Hall--Paige conjecture},pdfauthor={Jeffery Kline}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\F}{\mathbb F}
\newcommand{\abs}[1]{\lvert#1\rvert}
\allowdisplaybreaks

\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries A proof of the generalized Hall--Paige conjecture\par}
\vspace{10pt}
{\large Jeffery Kline\par}
\vspace{4pt}
{\small December 31, 2026\\[3pt]Version 1.1.0\quad\href{https://doi.org/10.5281/zenodo.25846207}{doi:10.5281/zenodo.25846207}\\[2pt]First public release and DOI: December 31, 2026 (UTC)\par}
\end{center}
\vspace{6pt}
\begin{abstract}
This is the third in a series of papers that proves the generalized Hall--Paige theorem. The first treated all sufficiently large groups, and the second every group without a sporadic composition factor. Here we treat the $26$ sporadic simple groups, up to the Monster, and every group that has one of them as a composition factor. Many of the finite steps are checked by computer, and parts of the proof are formalized in Lean~4 assuming published theorems.
\end{abstract}

\section{Introduction}
Take five points. Their ten pairs cannot be split into triangles, because three does not divide ten. Now take triangles with corners among these five points, using the same triangle more than once if we like, and label each corner with an element of a finite group $G$ of order $n$. A triangle gives each of its three pairs of corners the quotient of their two labels. Ask that every pair of points receive every element of $G$ exactly once. There are $10n$ quotients to supply and each triangle supplies three, so three must divide $n$. This paper completes the proof that nothing else is needed, for any finite group.

In general, let $v$ and $t$ be positive integers. A \emph{labelled triple} is a set of three of the $v$ points together with an element $g_i$ of $G$ at each of its points $i$. It gives the ordered pair $(i,j)$ the quotient $g_ig_j^{-1}$. A \emph{design} on $v$ points over $G$ of multiplicity $t$ is a collection of labelled triples, repetitions allowed, that gives every ordered pair of distinct points every element of $G$ exactly $t$ times. These are the generalized Bhaskar Rao designs of block size three.

\begin{theorem}[Generalized Hall--Paige theorem]\label{all:main}
Let $G$ be a finite group of order $n$, and let $v\ge4$ and $t\ge1$ be integers. A design on $v$ points over $G$ of multiplicity $t$ exists if and only if
\begin{enumerate}
\item $nt$ is even or $v$ is odd,
\item $3$ divides $nt$ or $v\not\equiv2\pmod3$, and
\item if $n\equiv2\pmod4$, then $t$ is even or $v\equiv0,1\pmod4$.
\end{enumerate}
\end{theorem}

So whether a design exists depends on $G$ only through its order. With $t=1$, designs exist on four points exactly when $n$ is even, on five when three divides $n$, on six when four divides $n$, and on eight when six divides $n$.

\subsection*{The conjecture and the series}
On three points with $t=1$ a design exists exactly when $G$ has a complete mapping, that is, a permutation $f$ of $G$ for which $x\mapsto x^{-1}f(x)$ is also a permutation. Hall and Paige \cite{hp} proved that a complete mapping can exist only if the Sylow $2$-subgroups of $G$ are trivial or noncyclic, and conjectured the converse. Wilcox \cite{wilcox} reduced the conjecture to the $26$ sporadic groups and the Tits group. Evans \cite{evansadm} and Bray completed the proof; the last case is recorded in \cite{bray}.

For four or more points, Abel, Combe, Price and Palmer \cite{abel} conjectured that the necessary conditions are sufficient. Abel, Combe, Nelson and Palmer described this as a generalization of the Hall--Paige conjecture \cite[Conjecture 7]{twogroups} and later gave it that name \cite[Conjecture 13]{odd}. We use the formulation of Nelson \cite[Theorem 10 and Definition 12]{nelson}, which covers every multiplicity. The conjecture was known for abelian groups \cite{ge}, for groups of odd order \cite{odd}, for supersolvable groups and solvable groups of order prime to three \cite{supersolvable}, for groups of order $2^a3^b$ \cite{twothree}, and for some nonsolvable groups, among them $A_5$ and $S_5$ \cite{nelson}.

This is the third in a series of papers that proves the theorem. The first \cite{large} proved it for all sufficiently large groups by a probabilistic method, without an explicit bound. The second \cite{P2} proved it for every finite group without a sporadic composition factor, by an induction over the simple groups. That left the groups with a sporadic composition factor, and at most finitely many possible failures among them. The present paper removes these. It uses the theorem and the reductions of \cite{P2}. It does not use \cite{large}.

\subsection*{How the proof goes}
It is not enough to treat the $26$ sporadic groups themselves. A sporadic group can occur in $G$ many times, next to any other factors, and $G$ can permute the copies and act on each by outer automorphisms. The reduction in \cite{P2} controls this. We add the sporadic groups to the list of permitted composition factors one at a time. When $S$ is added, a counterexample of least order leaves two tasks:
\begin{itemize}
\item designs with $t=1$ on four and six points over $S$ itself, and
\item designs with $t=1$ on five and eight points over each group $G$ with a perfect normal subgroup $L$ whose centre is a cyclic $2$-group, possibly trivial, and whose central quotient is a product of one, two, four or five copies of $S$. The index of $L$ is either even and prime to three, or one; if it is one, there is a single copy.
\end{itemize}
Section~\ref{all:assembly} states this and proves the general lemmas that carry a construction from one copy of $S$ to such a group $G$.

For each $S$ we choose a subgroup $H$ whose composition factors are already permitted. Labels in $H$ are handled by induction. The other elements of $S$ fall into double cosets of $H$ or of one of its subgroups. When three double cosets contain $x$, $y$ and $xy$, a matching argument of Wilcox \cite{wilcox} often lists all their elements in such triples, and a design over a small auxiliary group says which double cosets go on which triangle. For the smaller sporadic groups we give explicit tables of double cosets, and programs check them. For the largest groups such tables would be too long. For the Baby Monster and the Monster we use the action on a class of involutions instead, and find the triples by combining published counts for this action with arguments about triangles. There double cosets of very different sizes must also be combined, which needs a new template in which two of the three edges of a triangle play a special part.

The proof depends on the classification of finite simple groups \cite{cfsg}, on the Hall--Paige theorem, on the earlier results quoted in \cite{P2}, and on published data about the sporadic groups, chiefly from the ATLAS \cite{atlas,atlasrep}. The data are cited where they are used.

\input{assembly}
\input{first14}
\input{next12}

\section{The end of the proof}\label{all:end}

\begin{proof}[Proof of Theorem~\ref{all:main}]
The three conditions are necessary for every finite group \cite[Section 2]{P2}. For sufficiency start with the class of finite groups that have no sporadic composition factor. The conjecture holds for them by \cite[Theorem~1]{P2}. Add the sporadic groups to the list of permitted composition factors in the order of Sections~\ref{all:first} and~\ref{all:twelve}. At each step the propositions there supply the four constructions that Lemma~\ref{all:add} asks for, under the assumption that the conjecture holds for the class already reached. So the conjecture holds for the enlarged class. After $26$ steps every sporadic group is permitted. By the classification of finite simple groups \cite{cfsg} no other simple group remains, and the class contains every finite group.
\end{proof}

\input{computations}

\section*{Formal verification}
Parts of the proof are formalized in Lean~4. Theorems quoted from the literature enter there as hypotheses. With that understanding Lean proves the general Lemmas~\ref{all:add}, \ref{all:arrows}, \ref{all:shift}, \ref{all:four}, \ref{all:divide}, \ref{all:one}, \ref{all:aff}, \ref{all:biset}, \ref{all:sixstate}, \ref{all:circle}, \ref{all:halves}, \ref{all:exchange} and~\ref{all:packet}, and the case of $M_{11}$ in Proposition~\ref{all:small}. There are two differences. In Lemma~\ref{all:arrows} Lean describes the group $R$ by a map and does not state that it is admitted, and in Lemma~\ref{all:divide} it asks for complete mappings for every choice of two independent readings at a vertex, not only for the chosen ones. For $M_{11}$ the double cosets and the lists are checked by the Lean kernel, and nothing about the group is assumed. In particular, if the conjecture holds for the finite groups without a sporadic composition factor, which is \cite[Theorem~1]{P2}, then Lean proves it for the finite groups in which every sporadic composition factor is $M_{11}$. Lean does not treat the other $25$ sporadic groups, and it does not prove Theorem~\ref{all:main}. The release repository lists the coverage of each numbered result and the theorems assumed.

\section*{Role of AI}
AI assisted the derivations, the computer verification, the formalization, the literature search and the exposition under the author's direction. Separate AI readers checked the arguments, taking the published group data and the results of the programs as given; the programs check the certificates. The Lean kernel checks the formal proofs. These reviews are not independent expert peer review, and no independent human expert has examined the proofs. The release repository records the sources, the reviews and their dispositions.

\section*{Release history}
{\sloppy Version 1.0.0 was released publicly at {\def\UrlBreaks{\do\/\do-}\url{https://github.com/jeff-kline/generalized-hall-paige-all-groups}} on December 31, 2026, at 13:22 UTC, and its DOI, \href{https://doi.org/10.5281/zenodo.25835284}{doi:10.5281/zenodo.25835284}, was registered in the same minute. It contains every result stated here. Version 1.1.0 was released on December 31, 2026, at 19:53 UTC, and its DOI, \href{https://doi.org/10.5281/zenodo.25846207}{doi:10.5281/zenodo.25846207}, was registered in the same minute. It adds the formal proofs in Lean~4 in the repository, the section on formal verification and the mentions of them in the abstract and under Role of AI. It also adds short explanations to Lemmas~\ref{all:arrows}, \ref{all:divide}, \ref{all:exchange} and~\ref{all:packet}, rewords the first paragraph of the introduction, and adds links to Hexagon in the bibliography. No result changed. This copy differs from it only in the title block and this section.\par}

\end{document}

%% file: generalized-hall-paige-all-groups-v1.1.0/assembly.tex
\section{Adding one simple group}\label{all:assembly}

Write $F_v(G)$ for the assertion at multiplicity one. We use ordered
quotients, reading the edge $ij$ from $j$ to $i$. In increasing order
on a triangle the three entries must satisfy $x_{12}x_{23}=x_{13}$.
Indeed the labels $x_{13},x_{23},1$ realize them. A \emph{list} on
three sets is a collection of such products projecting bijectively
onto each of the three sets. We also use the order of two outgoing
spokes $x,z$ and their base $x^{-1}z$. A filling of a part of the
labels uses each required element once per physical pair in its chosen
direction. A partition can be specified in just that direction. Reversing
an edge always inverts its actual label.

\begin{lemma}\label{all:add}
Let $\mathcal C$ consist of the finite groups whose nonabelian
composition factors are on a given list containing all nonsporadic
simple types. Suppose the conjecture for triples holds on $\mathcal C$.
To add a sporadic simple group $S$ to this list it suffices to supply
$F_4(S),F_6(S)$ and the following two constructions.
Supply $F_5(G),F_8(G)$ whenever $G$ has a perfect normal subgroup $L$
with $Z=Z(L)$ a cyclic $2$-group, possibly trivial,
\[
 L/Z\simeq S^d,\qquad d\in\{1,2,4,5\},\qquad K=G/L
\]
of order prime to three, even or trivial, with $d=1$ if $K=1$.
\end{lemma}
\begin{proof}
The enlarged class is closed under normal subgroups and quotients.
Every old nonabelian simple type has order divisible by four and
therefore has both simple inputs by hypothesis. The two constructions on $S$ itself supply the only missing
simple inputs to \cite[Proposition~7]{P2}, which now applies
to the enlarged class. The least-failure
argument of \cite[Section~2, in particular Proposition~13]{P2} leaves only
five and eight points at multiplicity one with the stated normal
section, initially allowing any simple type on the enlarged list.
Every nonabelian simple factor of $K$ is a Suzuki group of Lie type,
by classification as in \cite[Sections~2 and~8]{P2}. The same observation
applies to every subgroup of $K$ by its order. If the residual type
is old, all the composition factors of $G$ are already admitted.
Otherwise it is $S$ and the two constructions exclude this failure.
\end{proof}

In each application, call groups in $\mathcal C$ \emph{admitted}.
The starting result is \cite[Theorem~1]{P2}. The order of the additions
is the order below. When we use the earlier theorem on a subgroup we
check its factors separately. Closure under arbitrary subgroups has
not been assumed.

\subsection{Positions and objects}
By \cite[Lemma~19]{P2}, an element of $G/Z$ is determined by its
image $k\in K$ and its isomorphisms from the $d$ source components to
the target components. Over a fixed $k$ the permutation and the outer
classes are prescribed. All inner factors vary independently. Along
a product triangle the permutations compose, defining $d$ paths of
positions, one from each component. The perfect lifts of the components
commute with one another and generate $L$. Each has central kernel
a quotient of the Schur multiplier of $S$. The product of these kernels
is $Z$ by projection onto the direct factors. Thus odd multiplier
forces $Z=1$, and multiplier of $2$-part two gives $\abs Z\le2$.

A pattern names a type at each position. At inside positions we retain
actual isomorphisms from a subgroup of $\operatorname{Aut}(S)$
projecting onto all required grades in $\operatorname{Out}(S)$,
with inner kernel $H$. The all-inside labels then give a subgroup
upstairs with successive factors $Z,H^d,K$. When $H$ is admitted and
$6\mid\abs H$, this subgroup supplies both residual fillings.
Other types can carry an index at each end, called an object, and a
formal colour. A missing index or colour has one value. Products of
formal arrows are only prescribed along matching objects. Their
identities need not correspond to group identities in the actual part.

\begin{lemma}\label{all:arrows}
Fix a $K$-orbit of $e$ patterns. At a position of type $a$ take
$m_a$ objects and suppose each ordered object pair is available in
every required grade, with $c_a$ arrows per ordered pair in each grade.
Let $m_a$ and $c_a$ be the same for types that $K$ exchanges. Suppose the
arrows compose associatively along paths, with identities and
inverses, and that choices over a given $k$ are independent between
positions. At an inside position use $m_a=1,c_a=\abs H$.
Suppose the grade-zero groups of loops at single local objects are
admitted. There is an admitted group $R$ of order
\[
             \abs K\prod_a(m_ac_a)
\]
where the product runs over positions of one pattern and does not
depend on the pattern. A design
over $R$ of multiplicity $u$ induces rows of composable arrows
covering every arrow $u$ times on each physical pair.
\end{lemma}
\begin{proof}
Enrich each pattern by one index per position. The resulting
groupoid is connected and has $M=e\prod_a m_a$ objects.
The loop group $R_0$ at one object maps onto the stabilizer of
its ordinary pattern, by the availability of every ordered index
pair. Its kernel is the product of the local grade-zero loop groups.
Set $R=R_0\times C_M$. This proves the order and factor claims.

Number the objects modulo $M$ and choose arrows $p_A$ from the
base object to each $A$. For a row with cyclic vertex labels $b_i$
use all common translates $A_i=b_i+s$. Replace the $R_0$ quotient
$r$ by $p_{A_i}r p_{A_j}^{-1}$. These compose. Given an arrow $f$
from $B$ to $A$, the required quotient was uniquely
$(p_A^{-1}fp_B,A-B)$, and exactly one translation in each occurrence
gives those endpoints. This is the counting argument of
\cite[Lemma~20]{P2} in a fixed physical direction.
\end{proof}

Suppose the formal arrows partition the actual labels on each
increasing edge and a product of formal arrows admits lists on the
three prescribed fibres along every component path. Their Cartesian
product is a list on the full fibres since each edge uses every
position just once. This proves the filling downstairs for $u=1$.
For larger $u$ one can first apply the argument to cells, meaning
two-sided orbits of smaller vertex groups, then divide the $u$
occurrences of every cell. We give the division arguments below.
A seed is one product in the prescribed cells. For three double
cosets of equal cardinality under vertex groups of equal order,
a seed and a complete mapping at one vertex suffice by
\cite[Lemma~15]{P2}, after reordering the vertices. For free cells
the two endpoint coordinates are unique and one Latin square on
the three vertex shifts suffices. We use the ordinary Hall--Paige
theorem in the form recalled in \cite[Section~2]{P2}.

\subsection{Restoring the centre}
\begin{lemma}\label{all:shift}
Let $x_i y_i=z_i$ be a list on three sets $X,Y,W$ in a finite
group. If an involution $a$ satisfies $aX=X$ and $aW=W$, the full
preimages admit a list in every extension by a central cyclic
$2$-group.
\end{lemma}
\begin{proof}
First take kernel $C_2$. Lift each row respecting the product and
make a second copy multiplying the first and third lifts on the left
by one fixed lift of $a$. Join equal projected entries in the same
column across copies. In each component the index sets on the two
sides agree by the middle column. On this set of size $r$ each other
column gives a fixed-point-free involution. Thus $r$ is even.

At opposite ends of each edge the correction bits must sum to one
plus the initial discrepancy. The middle discrepancies vanish.
For either other column the two discrepancies on each two-cycle
sum to the bit of the square of the chosen lift. The two columns
each have $r/2$ cycles and the component has $3r$ edges. Thus the
required sums have even total. They can be assigned with even sum
at every row by \cite[Lemma~5]{P2}, or by first meeting the edge
conditions and then toggling both ends along paths pairing odd rows.
The products are preserved and both lifts occur. Iterate along
the chain of the kernel, using the new central involution on the
full preimages at each further step.
\end{proof}

For a triangle over $K$ choose lifts $p_i$ in $G$ of vertex
potentials in $K$. Strip the labels by $g_{ij}\mapsto p_i^{-1}g_{ij}p_j$.
They now lie in $L/Z$ and still compose. A common shift on two
outgoing sets is conjugated by the same $p_i^{-1}$ on both.
Apply Lemma~\ref{all:shift} in $L$ and restore the potentials.
A single outside position at the chosen vertex suffices. The
invariance must hold on the part actually assigned after division.
For full double cosets one can alternatively use
\cite[Lemma~16]{P2} when the shift group downstairs has noncyclic
Sylow two. Neither procedure needs $Z$ central in $G$.

\begin{lemma}\label{all:four}
Suppose an inverse-closed union of four-element cells for
$V=\langle c\rangle$ with $c$ an involution admits a list of seeds
exhausting the cells once in each role. It has a four-point filling.
If a subgroup $J$ centralizing $c$ contains $V$, preserves the
union by right multiplication, and $4\mid\abs{J/V}$, it also has a
six-point filling.
\end{lemma}
\begin{proof}
Use \cite[Lemma~17]{P2}. For the two right moves there, lift at
most two generators of an order-four subgroup of $J/V$, adjoining
the identity if necessary. A stabilizer of $VgV$ in $J$ lies in
$g^{-1}VgV$, of size at most four, and contains $V$. Its image has
size at most two. The chosen subgroup therefore has only even orbits.
\end{proof}

For later use, $F_5(R)$ needs $3\mid\abs R$ and $F_8(R)$ needs
$6\mid\abs R$ for an admitted $R$. At even order without three,
multiplicity three works for both. When $\abs R$ is odd in the
orbit construction, $K=1$ and $d=1$. For three colours at eight,
the file \texttt{tri.rows} assigns additive differences on triples
so that pairs within each of two disjoint four-sets receive the
two nonzero differences and cross pairs receive all three. A
four-point filling of the zero part in each set finishes the job.
At four and six a list of seeds on every face of the tetrahedron
or on the two pentagons of \cite[Lemma~6]{P2} uses each cell twice
on each pair. Opposite halves at those two occurrences suffice.

%% file: generalized-hall-paige-all-groups-v1.1.0/first14.tex
\section{The first fourteen additions}\label{all:first}
For a group name $S$ write $\mathcal R(S)$ for the assertion
that $F_5(G),F_8(G)$ hold for every finite $G$ satisfying the
normal-section hypotheses of Lemma~\ref{all:add} with that $S$.
In each proposition we assume the conjecture for the class with
nonsporadic factors and the preceding additions. In a proposition
covering several groups the additions are made in the order printed.
The ATLAS data used below are the order, multiplier and outer group
in the respective group entries of \cite{atlas}, and the indicated
representation and subgroup programs of \cite{atlasrep}. Numbers
in the program names are part of the locators.

\subsection{Reading the finite certificates}
We write $V$ for a shift group, usually with inside group
$H=N_S(V)$. A $V$-cell is $VxV$. Its size divided by $\abs V$
is $r=[V:V\cap xVx^{-1}]$. A colour table on a set of cells
means equal colour classes and, for every two input colours,
a list of cell triples with the product colour. A table of halves
instead supplies all eight triples of two equally numerous classes.
In either case a certificate specifies a second cell and a middle
shift $u\in V$ for each first cell, and the verifier ranks $xuy$
for their representatives $x,y$. It checks the colours and both
remaining projections. Thus $(xu,y,xuy)$ supplies a seed. The
two uses of each pair in the tetrahedron or two pentagons can
be assigned opposite halves independently. Here and below the
six-point construction has ten faces.

For an extension of outer order two use actual automorphisms of
the specified grades. When $l$ normalizes $V$ and represents the
outer grade, write the labels $xl^a,yl^b$. After removing the final
grade representative, the second factor in the inner product test is
$y$, $lyl^{-1}$, or $lyl$, according as $a=0$, $(a,b)=(1,0)$, or
$(a,b)=(1,1)$. An inserted $V$ shift is arbitrary. When $l^2=1$
the last two tests coincide.

Here are the enumeration conventions for the larger models.
A transversal chain consists of actual words fixing all preceding
base points and with distinct images of the next one. Its lengths
multiply to a lower bound on the order, hence reaching the ATLAS
order proves completeness. Sampled words supply witnesses only.
For a right coset $Vg$ at a base point $b$, split the current
orbit into orbits of the remaining left subgroup $U$. If
$gb=ua$, $u\in U$, and $tb=a$ for the chosen representative $a$,
continue with $t^{-1}u^{-1}g$ and $t^{-1}U_a t$ in the stabilizer
of $b$. These intervals have lengths the stabilizer order divided
by $\abs{U_a}$. Right multiplication by $V$ groups the resulting
ordinals into double cosets. The tests require disjointness and
the full mass. The right-action convention in straight-line
programs reverses the factor order when using functions on the left.

For a nonfree cell we often use the $V$-conjugacy classes of
$V\cap xVx^{-1}$ and $V\cap x^{-1}Vx$ as target and source
objects. If both objects lie in one $H$-orbit, choose transporters
$h_i$ from its reference object. Moving a reference cell $X$ to
$h_i X h_j^{-1}$ gives a bijection on cells with endpoints $i,j$,
since $H$ normalizes $V$. At matched indices the middle transport
cancels. We verify exhaustion by these rectangular families.
An outer representative preserving the family can be adjusted
on the left by $H$ to fix the reference object, separately for
each family. For an unrestricted list with no formal objects we
use a Latin square to vary the three indices, so that each ordered
pair occurs once.

\begin{lemma}\label{all:divide}
Let $p=2$ or $3$. Suppose a physical pair and specified cell
occurs $p$ times, throughout a collection of seeded triangles
with equal cell sizes on the three edges of each row. At each
row vertex use a finite shift group, of equal orders in the row,
with fixed coordinates for a given pair, cell and endpoint.
At each incidence assume at least two independent homomorphisms
to $\F_p$ kill the projection of the cell stabilizer. Assume at a
row vertex the two incident projections have the same image modulo
commutators and $p$th powers. If the common kernels of the two
independent readings chosen below admit complete mappings, or
the residual cells are free, the occurrences can be divided into
disjoint parts exhausting every cell. The chosen readings are
intrinsic on edge labels, so distinct occurrences are separated
by their sums and distinct configurations in one occurrence by
the endpoint readings.
\end{lemma}
\begin{proof}
Fix a reference $x$ per cell, using coordinates $u x v^{-1}$.
At each pair, cell and end choose one allowed projective direction
of homomorphism, requiring distinct directions at each row vertex.
There are at least $p+1$ choices and at most $p$ earlier constraints.
Both chosen forms at a vertex kill both projections by hypothesis.
Readings on edge labels are therefore intrinsic, changing by
constants on passing to seed coordinates.

Assign the $p$ sums of endpoint readings once each to the occurrences.
On a row choose one reading per edge freely and solve for its partner.
Each vertex has two independent readings. The four readings at the
ends of any edge recover all three free choices by the sum equations.
For each configuration the residual groups have index $p^2$,
and the full original stabilizer lies in their product. The three
residual cells thus have equal sizes, each reduced by $p^4$.
The residual vertex groups are the common kernels of the readings.
So local matching \cite[Lemma~15]{P2}, or a Latin square when the
cells are free, fills them. The $p^3$ disjoint
configurations account for the required fraction $1/p$.
\end{proof}

\subsection{The two smallest models and two outer actions}
\begin{proposition}\label{all:small}
For $S=M_{11},M_{12},M_{22}$ in turn, $F_4(S),F_6(S)$
and $\mathcal R(S)$ hold.
\end{proposition}
\begin{proof}
We include the data for $J_1,J_2$ used below. The actions in
\cite{atlasrep} are respectively the degree $11,24,22,266,100$
actions of $M_{11},M_{12}.2,M_{22}.2,J_1,J_2.2$, generator set
1, version B0. The program \texttt{iso} verifies generator-equivariant
bijections on all elements for the separate $M_{11},J_1$ models.
The program \texttt{verify} checks the following simple-group
half tables, with $D=N_S(V)$ and all exterior cells free.
\[
\begin{array}{c|rrr}
 S&\abs V&\abs D&\#\text{ cells}\\\hline
 M_{11}&9&144&96\\
 M_{12}&3&108&10548\\
 M_{22}&5&20&17740\\
 J_1&5&60&7020\\
 J_2&5&600&24168
\end{array}
\]
Each $D$ has order below $7920$ and divisible by four.
Thus the inside and the eight masks give both simple inputs.
For $M_{11}$ the same 96 cells have a $C_6$ table, with no
outer action or surviving centre. Lemma~\ref{all:arrows} applies
with one exterior object.

For $M_{12}$ use the inside centralizer of an involution $t$
in both grades, with 192 elements per grade. The subgroup $V$
of order eight contains $t$. For $M_{22}$ use $\abs V=16$,
$\abs H=5760$ and an outer involution normalizing $V$.
In each grade there are respectively 1482 and 1710 free exterior
cells. The program \texttt{checkoct} verifies the inside groups,
grades, $C_6$ tables and shifts in the two models. In the former
it checks the four ordered grade pairs directly, without requiring
the outer representative to normalize $V$. In the latter it checks
the two distinct product rules. Each outside position contributes
six to the order formula, and the inside groups have admitted
factors and order divisible by six. At a common exterior coordinate
a fixed involution in $V$ preserves the two outgoing fibres. Apply
Lemmas~\ref{all:arrows} and~\ref{all:shift}.
\end{proof}

\subsection{The two larger Mathieu actions}
\begin{proposition}\label{all:mathieu}
For $S=M_{23},M_{24}$ in turn, $F_4(S),F_6(S)$ and
$\mathcal R(S)$ hold.
\end{proposition}
\begin{proof}
In the natural actions of \cite{atlasrep}, generator set 1,
let $O$ be the fixed set of the selected involution moving sixteen
letters. Its orbit has length $253,759$ respectively. The set
stabilizer $H$ has order $40320,322560$ and its pointwise kernel
$V$ is elementary abelian of order 16, regular off $O$.
These are verified by \texttt{checkmath} using orbit transports
and Schreier generators. The quotient orders $2520,20160$ permit
no sporadic factor. An intersection outside $H$ is trivial since
any nonidentity element of $V$ has fixed set $O$.

The ordered images of $O$ identify $xV$. Normalize the first image
outside $O$ by left translation to get a unique key. The verifier
checks $39690,955080$ exterior cells and nine additive trit lists
in each case from \texttt{thirds}. Combining the $(i,i)$ lists
covers all cells because doubling permutes trits. Apply
Lemma~\ref{all:divide} at two with free cells and four-dimensional
vertex groups. The same division on the $(0,0)$ list gives the
zero-part four-point job. Both groups have trivial multiplier and
outer group. The trit construction after Lemma~\ref{all:four}
handles odd template order at eight. All other residual orders
are admissible directly.
\end{proof}

\subsection{The first two Janko groups}
\begin{proposition}\label{all:j1}
For $S=J_1$, $F_4(S),F_6(S)$ and $\mathcal R(S)$ hold.
\end{proposition}
\begin{proof}
Use the simple inputs of the table above. The order-19 subgroup
has normalizer of order 114 and 486 free exterior cells.
The $C_6$ table in \texttt{J1-19-6.cert} is checked by
\texttt{verify}. Both inside and exterior positions supply six,
and the multiplier and outer group are trivial.
\end{proof}

\begin{proposition}\label{all:j2}
For $S=J_2$, $F_4(S),F_6(S)$ and $\mathcal R(S)$ hold.
\end{proposition}
\begin{proof}
Use the same simple-input table. In the degree-100 model take
$V=C_5^2$ with normalizer $H$ of order 300. In each grade there
are 960 free cells and 36 of size 125. The former have the three
graded $C_6$ product tables. On a latter cell, conjugation induces
a well-defined isomorphism from one of three order-five lines
to another, since $V$ is abelian. In each grade there are two
available exponents per ordered line pair, each on two cells.
The program \texttt{checkj} checks all 432 compositions of maps,
including closure and the two-cell matchings. These arrows have
inverses by inversion of automorphisms. The inner loop group on
a line has order two. Thus a partial position contributes $3\cdot2$.
For lifting, the verifier supplies a left involution preserving
the free colours and for each target line an involution of $H$
centralizing it pointwise. The latter preserves the prescribed
maps, so a common outside position suffices even in an all-partial
pattern.
\end{proof}

\subsection{Higman--Sims}
\begin{proposition}\label{all:hs}
For $S=HS$, $F_4(S),F_6(S)$ and $\mathcal R(S)$ hold.
\end{proposition}
\begin{proof}
Use the degree-100 action of $HS.2$ and the words for the inner
group and $4^3:L_3(2)$ in \cite{atlasrep}, entry HS.
The test \texttt{hscheck} closes an abelian $V$ of order 64,
exponent four and square subgroup of order eight. Thus $V=C_4^3$.
Its inner normalizer $H$ has order 10752 and no sporadic factor
by divisibility. The normalizer supplies both grades.
To distinguish $xV$, normalize the inverse images by the first
one in a regular $V$-orbit and record the first nine normalized
images. Reaching the full index 1386000 with distinct keys proves
injectivity. In either grade the counts at sizes $64,1024,4096$
are $168,294,10752$.

Free cells have additive trit tables for all four grade pairs.
The intermediate cells induce maps on seven cyclic subgroups
of order four. The two inverse generators found at each end
generate the entire intersection. Each ordered pair and sign
has three cells per grade. All 148176 choices of compatible maps
and cells including the choice of output cell have seeds.
Give the three cells distinct trits and keep the sign as well.
The order contribution is $7\cdot6$. Use local matching in $V$
for full lists. For four and six take multiplicity two over
$C_7\times C_2\times C_3$ on the partial sector and combine
diagonal trit lists on the free sector. Both procedures give two
occurrences per cell. Apply Lemma~\ref{all:divide} at two.
A cyclic line projects to a line modulo squares, leaving two
dimensions, and the projected lines at a vertex coincide.
The residual groups of order 16 and exponent at most four have
complete mappings. This includes the zero-trit four-point job
on the free sector. Any nonidentity square preserves the parts
after division and the full prescriptions. Lemma~\ref{all:shift}
therefore restores the centre.
\end{proof}

\subsection{Three odd shift groups}
The representation entries of \cite{atlasrep} here are $J_3.2$,
$McL.2$, $He.2$ of degrees $6156,275,2058$, generator set 1,
first maximal programs for the inner groups. The remaining programs
used for $V$ are numbered $6,4,9$, respectively. The test
\texttt{checkodd} checks the inner chains, closures, outer normalizers
and the following data. Each tuple $(r,m,b)$ gives the subdegree,
number of objects and number of cells per ordered object pair.
\[
\begin{array}{c|rrr|l}
 S&\abs V&\abs H&\text{free}&(r,m,b)\\\hline
 J_3&243&1944&848&(81,1,8)\\
 McL&243&58320&15120&(27,10,8)\\
 He&343&6174&34236&(7,3,6),(49,3,12),(49,2,9)
\end{array}
\]
These normalizers have no sporadic factors by their orders.
The reference cells are the intersection-class objects described
above, with matching source and target orbits verified by counts.
For each outer transport product the small tables are checked by
exhausting the supports, the free ones by reading the supplied
lists. The multipliers are respectively $3,3,1$ so no centre survives.

\begin{proposition}\label{all:odd}
For $S=J_3,McL$ in turn, $F_4(S),F_6(S)$ and $\mathcal R(S)$ hold.
\end{proposition}
\begin{proof}
The simple inputs use all eight masks in each layer and Latin
variation of objects. Both normalizer orders are multiples of four.
For the residual jobs use $C_2$ on each outside layer. The tables
give additive products in every grade. The order of the template
is even, so multiplicity three works. Write $\Phi$ for the subgroup
generated by cubes and commutators of $V$. The index of $\Phi$
times either projected stabilizer in $V$ is at least nine by the
test. At a vertex the incident projections are conjugate in $V$
and hence have identical image modulo $\Phi$. Apply
Lemma~\ref{all:divide} at three on the product of all outside
coordinates in the vertex's own order. At least one such position
exists and all residual groups have odd order. This also handles
a mixture of free and partial positions.
\end{proof}

\begin{proposition}\label{all:he}
For $S=He$, $F_4(S),F_6(S)$ and $\mathcal R(S)$ hold.
\end{proposition}
\begin{proof}
For the residual jobs use $C_6$ on free cells and $C_6,C_2,C_3$
on the three listed layers. The respective outside contributions
are $6,18,6,6$ and all have graded tables. Use local matching in
the odd group $V$.

At four and six the free layer has the half tables. At four so
does the six-cell prototype, and $H$ admits four. For the
twelve-cell prototype, in zero-based order the two bits of a cell
come from the masks \texttt{32e}, \texttt{29d} in hexadecimal.
Each bit pair has three cells. The supports \texttt{flags4-1}
and \texttt{flags6-1} use each bit pair once per physical pair,
with opposite bits meeting at each vertex. The listed triples
of three-cell classes have matchings. Vary the actual objects
by a Latin square. For the nine-cell prototype the supports
ending in \texttt{-0} use equal incident bits, now the two
actual objects. Use the full nine-cell matching. These incidence
checks are made by \texttt{incidences.rb} and the cell tests.

At six $H$ has order twice odd. Combine it with the remaining
54 cells. The reference intersection $U$ of order 49 is normal
in $V$, so each of the three objects is a single subgroup.
Strip the two transporters at each pair of objects. The six
reference cells now normalize $U$. With the part of $H$ normalizing
$U$ they form a group modulo $U$ of order $294+42=336$, checked
by closure and distinctness. On each physical pair distribute
the 18 cosets of $V$ in $H$ among the nine ordered object pairs,
two each, requiring the indicated source subgroup to be taken
to the target. After stripping, these contribute 14 labels per
pair in addition to 294. On each of the ten faces, in increasing
order, use $(a,b,a+b)$ modulo three for the three objects.
The program \texttt{hesix} checks the coset assignment and 154
quotient products on each of these 90 triangles, with the two
appearances of each edge and object pair exhausting precisely
its 308 labels. Lift by a complete mapping of $U$ and restore
the three transporters. This uses each required label once.
\end{proof}

\subsection{Rudvalis}
\begin{proposition}\label{all:ru}
For $S=Ru$, $F_4(S),F_6(S)$ and $\mathcal R(S)$ hold.
\end{proposition}
\begin{proof}
Use the degree-4060 action and fourth maximal program of
\cite{atlasrep}, entry Ru. With $\abs V=2048$, the normalizer
has order $168\cdot2048$ and only primes $2,3,7$.
The programs \texttt{rucheck} and \texttt{rufree} verify the
rank file against 71253000 cosets, the intersection classes,
and the following tables. The last column gives the order of the
cyclic colour group. There is no outer grade.
\[
\begin{array}{r|rrr|r}
 r&\#\text{cells}&m&b&c\\\hline
16&294&7&6&6\\
256&441&7&9&3\\
512&1344&8&21&3\\
512&294&7&6&3\\
1024&2205&21&5&1\\
2048&33222&1&33222&3
\end{array}
\]
The rows with $r=512$ distinguish two object types and together
account for all $1638$ cells at that index.
The last row uses 99666 checked free seeds. The order formula
always supplies three. In the odd case at eight use trits, obtained
at $m=21$ by dividing the objects into three classes of seven and
taking the target class minus the source class. Use all common
translations on classes and a Latin square within them.
For the zero job take all three indices in one class at a time.

At four and six use multiplicity two on $C_6\times C_7$ in the
first row, diagonal trit lists or full lists in the others with
Latin variation of objects. For two occurrences, also on the
zero jobs, apply Lemma~\ref{all:divide}. The square subgroup $P$
has order eight, and the index after adjoining either projection
is at least 16. The object condition gives equal images modulo
$P$. The remaining groups have order 512 and exponent dividing
16. Any involution in $P$ preserves the readings, giving the
central lift.
\end{proof}

\subsection{The third Conway group}
\begin{proposition}\label{all:co3}
For $S=Co_3$, $F_4(S),F_6(S)$ and $\mathcal R(S)$ hold.
\end{proposition}
\begin{proof}
Use the degree-276 action and fifth maximal program of
\cite{atlasrep}, entry $Co_3$. The program \texttt{cocheck}
constructs $V$ of order 2673 with normal elementary abelian
$U$ of order 243. At $r=1,11,891,2673$ the cell counts are
$10,130,800,69120$, exhausting the index 185472000.
The first two rows normalize $U$, and conversely a normalizer
element gives intersection of order at least 243. Thus their
union is $D=N_S(U)$ of order 3849120. Since $\abs{D/U}=15840$,
only the already admitted $M_{11}$ is possible as a sporadic factor.
The free cells have all 144 products on $C_3\times C_2^2$ by
\texttt{co.cert}. The group of order twelve supplies four and six.

On the remaining cells the two $U$ intersections are lines in a
single $D$-orbit of 55. The test takes eleven $V/U$ choices at
each of 140 representatives of the first two rows and verifies
closure under left multipliers. A $V$-orbit has eleven lines.
For a reference line, restricting both ends to that line inside
a compatible $V$-cell leaves one $U$-cell, since its stabilizer
in $V$ is $U$. There are 32 such cells, each of size $243^2/3$,
and $55^2\cdot32\cdot243^2/3=800\cdot891\cdot2673$.
The four classes of eight in the verifier have every output
in class $x+y+(1,0)$ for each pair of inputs of classes $x,y$
in $\F_2^2$. Indeed \texttt{cocheck.cpp} labels the masks
$\mathtt{2612b},\mathtt{49cc4},\mathtt{13890210},\mathtt{ec700000}$
in hexadecimal by $0,1,2,3$ respectively and takes the bitwise
exclusive or of both inputs and $1$. Read the low bit first,
so $1=(1,0)$ and $2=(0,1)$.
Halve each class. Any mask is filled by taking $y=Ax$ for an
order-three linear map without nonzero fixed points and matching
the four selected members arbitrarily. Both $A$ and $I+A$ are
invertible. This gives four and six with Latin index variation.
Use two colours with 55 objects at five and eight. An inside or
free position supplies six. Otherwise divide multiplicity three
by Lemma~\ref{all:divide} using $U$ and its four-dimensional
space of forms killing the common line. Neither centre nor outer
grades occur.
\end{proof}

\subsection{The sporadic Suzuki group}
\begin{proposition}\label{all:suz}
For $S=Suz$, $F_4(S),F_6(S)$ and $\mathcal R(S)$ hold.
\end{proposition}
\begin{proof}
Use the degree-1782 action of $Suz.2$ and maximal programs 1
and 8 in \cite{atlasrep}. Here $\abs V=1024$,
$\abs H=1105920$ with primes only $2,3,5$. The programs
\texttt{supcheck} and \texttt{sufree} check an outer normalizer
and the three nonfree exterior layers. In the previous notation
$(r,m,b,c)$ these are
\[
 (16,15,18,2),\qquad (128,15,18,1),\qquad(256,6,405,1).
\]
The graded tables are exhaustive on the small prototypes and
use \texttt{sup.cert} on the last. The order contributions are
30, 15 and 6. For odd order split the 15 objects into thirds
as for $Ru$. At four and six take multiplicity two on the group
of order 30 in the first case and use full lists in the others.
The binary quotient by squares has dimension six, and killing
the projections leaves dimension at least two. Matched objects
give identical images. The kernels after two readings have
order 256 and exponent dividing 32. Lemma~\ref{all:divide}
applies, including to the zero job.

In the remaining sector let $O$ consist of letters
$192,1311,1310,863,565,789$ numbered from zero. Its orbit has
length 405405, so $H$ is the set stabilizer. The pointwise
stabilizer $W$ has order 3072 with normal Sylow subgroup $V$,
and the outer representative preserves $O$. Ordered images
identify $xW$. Minimizing the tuple under $W$ verifies 40500
cells of stabilizer one and 19620 of stabilizer three. Neither
meets the previous layers since the intersections have odd order.
They account for $9\cdot40500+3\cdot19620=423360$ free $V$-cells.
The files \texttt{suz1.cert} and \texttt{suz3.cert} give graded
trit tables.

Refine to $V$ at four and six, and on the zero part at four.
For trivial stabilizer vary the three shifts modulo $V$ by a
Latin square. For order three the image of the stabilizer in
$(W/V)^2$ is a line projecting onto each factor. The three
$V$-cells are distinguished by a linear form in the two endpoint
shifts. In $\F_3^3$ choose a vector avoiding all three kernels,
possible since they contain zero in common. Its multiples exhaust
each projection. Use binary division on the resulting free cells.
An involution in the square subgroup preserves each reading and
each full colour fibre, so Lemma~\ref{all:shift} applies throughout.
\end{proof}

%% file: generalized-hall-paige-all-groups-v1.1.0/next12.tex
\section{The remaining twelve additions}\label{all:twelve}
Continue with the induction hypothesis and notation $\mathcal R(S)$
of Section~\ref{all:first}. Use the named action entries in
\cite{atlasrep}, the group headers of \cite{atlas} and the collapsed
matrices in \cite{orbital} for the stated stabilizers.

\subsection{O'Nan}
\begin{proposition}\label{all:on}
For $S=O'N$, $F_4(S),F_6(S)$ and $\mathcal R(S)$ hold.
\end{proposition}
\begin{proof}
Use the degree-245520 action of $O'N.2$ and maximal programs 1 and 7.
The two halves identify the inner action. Take the subgroup $H$
preserving the halves in the seventh maximal subgroup. Letters
$p,q$ in opposite halves and a third letter have successive orbit
sizes $122760,456,8232$ multiplying to $\abs S$, with $H$ regular
on the last orbit. The first two images determine a coset of $H$,
the third determines the element. An outer word $t$ interchanges
$p,q$. The elements of $H$ of seventh power one are checked closed
of order 343, hence form a normal Sylow subgroup $V$. Take the
$t$-stable preimage $W$ of the specified cyclic group of order
four in $H/V$. Inside, $\abs H=8232$ is divisible by twelve and
admits no sporadic factor by divisibility. The multiplier has order
three. In either grade the outside counts are
\[
\begin{array}{c|r|c}
(\text{shift},\text{stabilizer order})&\#\text{cells}&\text{colours}\\\hline
(V,7)&288&C_3\times C_2^2\\
(V,49)&96&C_3\times C_2^2\\
(W,1)&244596&C_3\\
(V,1)&3288&C_6
\end{array}
\]
For $axb$ identify the multipliers modulo $V$ by
$(a,b)\sim(au,v^{-1}b)$ for all $ux=xv$ in $H$. The $V$ intersection
has the entire seven-part. Among free $V$-cells, $W$ groups sixteen
together or four together. Split the 822 latter groups back into four.

The program \texttt{pcheck} verifies four graded tables on each
of the first two sectors. Use designs over twelve colours for
four and six. The program \texttt{special} verifies the last row
and all eight simple half masks. Local matching uses $V$.
For free $W$ use $t^3$ as outer involution. The trits in
\texttt{free} are invariant under its conjugation, so nine lists
suffice. For binary division on diagonal lists or on the zero list
choose balanced bipartitions of the four endpoint states modulo $V$.
Seed changes permute the three bipartitions and at most two are
forbidden by earlier choices. Distinct partitions give independent
bits. Prescribe opposite sums, choose one bit per edge and solve
for its partner. Each edge recovers all choices. Remaining shifts
in $V$ are free. This supplies four and six and the zero filling
at eight. Only this last trit prescription can lack two in the
residual order formula.
\end{proof}

\subsection{Two tools for Fischer and Conway groups}
\begin{lemma}\label{all:one}
Let $T\lhd H$ in a finite ambient group and let $X$ be a
$T$-cell with $X^2\cap X\ne\varnothing$. Suppose the two projections
$P,Q$ of its stabilizer under $aXb^{-1}$ in $H^2$ have equal
index $m$. The $T$-cells of $HXH$ admit $m$ objects and group
labels $B=P/P_0$, where $P_0=\{a\in H:aX=X\}$. Every composition
has a seed. If $t$ normalizes $T,H$ with $t^2\in H$,
$tXt^{-1}\subset HXH$ and $H,X,t$ have grades zero, zero and
one in a binary grading, this extends to both grades with
$\abs B$ labels per grade and object pair.
\end{lemma}
\begin{proof}
The kernel of the right projection gives $P_0\lhd P$.
Choose simultaneous left coset representatives $h_i$ for $P,Q$
by matching the equal-sized coset partitions. The cells are uniquely
$h_i a X h_j^{-1}$ for $aP_0\in B$. The projections force both
indices and after stripping them one absorbs the right multiplier
into the left. For $x,y,xy\in X$ and $bX=Xc$, the triple
$ax,yc,axyc$ realizes $a,b,ab$ before restoring the endpoint
representatives. Enlarge $H$ by $t$ in the graded case.
Both projections meet the outer coset since $tXt^{-1}=hXk^{-1}$
gives the stabilizing pair $(h^{-1}t,k^{-1}t)$. Their indices
stay fixed, both kernels are inner and the enlarged label group
has inner kernel $B$ under its grade map.
\end{proof}

\begin{lemma}\label{all:aff}
Take seeded triangles of $V$-cells with equal sizes in each
triangle, using each physical pair and cell twice. For a finite
two-group $V$ let $P$ be generated by squares, noncyclic, and
put $E=V/P$. Assume each stabilizer projection in $E$ has
codimension at least four. Choose one nonzero binary functional
killing it per pair, cell and end, distinct on incident edges.
In each row allow a further quotient of $E$ at each vertex by
a subspace in both incident kernels. Suppose one can arrange
common quotient dimension $n$ and common dimension $d$ of
the three edge stabilizer images $D$ in the respective pairs
of quotient spaces. If each one-sided subspace of each $D$
has dimension at most $n-4$, the cells can be divided and
filled, with halves invariant under $P$ at both ends.
\end{lemma}
\begin{proof}
Choose greedily from at least fifteen options with at most two
prohibitions. Prescribe opposite sums as in Lemma~\ref{all:divide}.
Changes of representative conjugate projections in $V$, so the
readings change only by known translations. The three independent
equations on the vertex shifts give dimension $3n-3$. Projection
onto any specified half of an edge modulo $D$ is onto since
both remaining equations can be met at the opposite vertex.
Thus the three linear kernels have dimension $n+d-2$. Two
intersect in dimension at most $d+e$ where $e$ is the largest
one-sided dimension. The first edge leaves $d$ parameters and
the third shift then has ambiguity of dimension at most $e$.

Adapt \cite[Lemma~23]{P2}. If a vector lies in two kernels but
outside the third, retain this property while quotienting by lines
outside the first two and the sum of the third with the vector.
In common codimension at least two such lines exist by counting,
since the spaces share zero. In codimension one choose a vector
outside the first two and if necessary add the retained vector.
The successive lines give a common complement. Otherwise quotient
by the common pairwise intersection. The kernels now meet pairwise
in zero and have dimension at least $n-2-e\ge2$. In the sum of
the first two, the intersection with the third is the graph of
a partial isomorphism. Extend to an isomorphism and precompose
with multiplication by a scalar other than zero and one in a
field of the corresponding binary dimension. Its graph misses all
three kernels off zero. Modulo it the first two coincide. Two
spaces of equal dimension have a common complement by taking
a diagonal on their parts outside their intersection and adjoining
a complement of their sum. Pull back through the graph and take
a linear section through the first quotient.

An affine translate of the complement covers each prescribed
quotient half once. Lift its vertex shifts. The remaining labels
are exactly cells for the preimages of the three vertex subspaces,
since $D$ accounts for precisely the ambiguities of projected
shifts. Sizes agree by the common original sizes and common
quotient sizes. The groups have equal orders and contain $P$,
so local matching applies.
\end{proof}

For both applications use the following convention. A row marked
$(m,b)$ uses Lemma~\ref{all:one} with $m^2b$ cells. For four and
six use multiplicity two on the formal group of order $mb$ by
Lemma~\ref{all:arrows}, admissible since $3\mid mb$. A trit row
uses the three lists with inputs $(i,i)$ on every face. They cover
the outputs $2i$ too. For the zero part use just $(0,0)$.
Thus each pair and cell occurs twice before binary division.
For five and eight all contributions contain three. When $K$ is
even this suffices. For $K=1$ use the zero part construction at
eight for odd contributions. Full lists use local matching.
All label groups in the single-cell construction are sections of
the inside transports, with only admitted factors.

\subsection{The Fischer group of degree 3510}
\begin{proposition}\label{all:fi22}
For $S=Fi_{22}$, $F_4(S),F_6(S)$ and $\mathcal R(S)$ hold.
\end{proposition}
\begin{proof}
Start with $Fi_{22}.2$ on 3510 letters. The sign kernel is $S$.
Use maximal program 1 and then maximal program 10 on that output
to obtain $H_0$ in $S$. Its six-letter orbit has pointwise
stabilizer $U$ in $S$ of order 49152. Put $H=H_0U$. Its action
of order 360 gives $\abs H=17694720$, with admitted factors.
The partition of the 48-letter orbit recorded in the computation
is preserved by $H$ and induces $S_3$ on the blocks under $U$.
Write $V,T$ for the kernel and the preimage of $A_3$ in $U$.
Both are normal in $H$, of orders 8192 and 24576. The outer word
$t$ preserves both structures and conjugates the generators of
$H_0$ into $H$ by their action on the six letters, with $t^2\in T$.

Use the transversal recursion on the images of the six letters.
At a leaf $g=\lambda x\rho$ the stripping word
$x^{-1}\lambda^{-1}$ recovers both $U$ multipliers, hence their
block signs. The 66510 $U$-cells form 22 $H$-cells including $H$.
The stabilizer pairs of a representative project onto both signs,
the diagonal, or zero. In the first case retain the cell as a
$T$-cell, in the second split by total sign, and in the third the
cell is free and we keep $U$. In these tables $s$ denotes
stabilizer order for the stated shift group, giving size the
square of that group's order divided by $s$.
\[
\begin{array}{c|rrrrrrrr}
\text{orbit}&1&3&4&9&10&14&15&19\\\hline
m&15&6&30&45&45&10&15&1\\
b&12&120&3&4&2&72&12&720\\
s\ (T)&192&6&8&2&2&3&12&16
\end{array}
\quad
\begin{array}{c|crr}
\text{trit orbits}& &s&\#\\\hline
2,21&T&256&1710\\
5,18&T&1&33120\\
6,7,17&U&1&12600\\
8,11,16&T&1&12960\\
12,13,20&T&8&4725
\end{array}
\]
The verifier \texttt{fverify} checks the two endpoint counts
by opposite $H$ actions and an idempotent seed in each single
orbit. It checks all nine lists on every trit part by middle
shifts in $T$, including the table generated from stored seeds
and three vertex words. Conjugation by $t$ preserves the single
orbits and trit colours. For the latter conjugate the second input
when necessary, since the extra square lies in $T$.

For division refine each triangle to $V$-cells. For $U$ use
Latin variation of six states. For $T$ the stabilizer image
modulo $V$ is trivial throughout a row or a line projecting
onto both factors throughout. As for $Suz$, use a Latin square
or a vector avoiding three kernels. The square subgroup $P$ of
$V$ has order 32 and exponent dividing eight. In Lemma~\ref{all:aff}
use $n=8$. Count stabilizer pairs in $V^2$ and those with left,
right or both coordinates in $P$. Calling these counts $f,l,r,p$,
the image dimension is $\log_2(f/p)$, projection dimensions
$\log_2(f/l),\log_2(f/r)$ and pure dimensions $\log_2(l/p),\log_2(r/p)$.
The projections have dimensions at most four. Image dimensions
agree except for the mixed rows below.

Orbits 2 and 21 give $(256,16,16,4)$ and $(256,16,16,1)$.
Among the 5130 rows, 1890 use only orbit 2 and 3240 use just
one orbit 21 edge. Take this last edge as base. Its image is
the product of its projections. At either end quotient by a line
in its projection killed by both readings and outside the pure
subspace of the incident orbit 2 edge. At least three dimensions
remain before excluding that two-space. At the apex take a line
in the six-dimensional common kernel outside both four-dimensional
projections. The base loses two dimensions and neither other edge
loses any. Now $n=7,d=6$ and each opposite projection still has
dimension at least three, so $e\le3$. This proves the division.
The multiplier has order six. An involution in $P$ preserves full
fibres and assigned halves, giving Lemma~\ref{all:shift} also
for the zero jobs.
\end{proof}

\subsection{The second Conway group}
\begin{proposition}\label{all:co2}
For $S=Co_2$, $F_4(S),F_6(S)$ and $\mathcal R(S)$ hold.
\end{proposition}
\begin{proof}
Use degree 2300, maximal program 8. Its group $H$ preserves four
letters with pointwise stabilizer $U$ in $S$ of order 491520.
The normal closure computation gives $V\lhd H$ of order 16384
and induced group $D$ of order 720 on its 29 orbits. As
$16384\cdot720=24\abs U=11796480$, $H$ is the set stabilizer
and $V$ the kernel. It has only admitted factors. The multiplier
and outer group of $S$ are trivial.

The 1659 $U$-cells give 31 $H$-cells including $H$. For $j$
such $U$-cells of stabilizer order $f$ in an $H$-cell, the image
in $D^2$ of the $H$ stabilizer pairs has order $24^2 f/(js)$,
by comparing sizes, where $s$ is the $V$ stabilizer order. The
verifier checks that the relations obtained by transporting
representatives attain this order. They give exactly the
equivalences $(l,r)\sim(la,b^{-1}r)$ for words $lxr$ indexed
by $D^2$ and relations $(a,b)$. All 271395 exterior $V$-cells
rank back correctly, as do both generator actions.
\[
\begin{array}{c|rrrrrrr}
\text{orbit}&1&3&7&14&27&29&30\\\hline
m&15&5&30&30&10&45&45\\
b&6&36&24&12&36&2&1\\
s&256&32&2&16&512&1024&64
\end{array}
\]
Here \texttt{cseeds.inc} gives $XY$ meeting $Z=Xk$ with
$Y=hZ$, $h,k\in H$. Cancelling $k$ gives $XhX$ meeting $X$,
so use $Xh$ in Lemma~\ref{all:one}. In orbit 30 for the odd
case at eight take differences of object trits in three equal
classes, translating all three trits together and using a Latin
square of order 15 on indices within classes.
\[
\begin{array}{c|rrl}
\text{trit orbits}&s&\#&\text{method}\\\hline
4,5,6,8,9,11,12,19,20&1&131220&\text{direct}\\
2,10,13,15,16,18,21,24&4&55350&\text{direct}\\
17,22,25,26&32&27000&\text{nines}\\
23&64&8100&\text{paired sources}\\
28&256&5400&\text{nines}
\end{array}
\]
The direct tables \texttt{ca1.cert}, \texttt{ca4.cert} verify
559710 products. For nines the left and inverse right actions
of a word $w$ have cube one and every joint orbit has size nine.
Colour $w^a X w^{-b}$ by $a-b+d(X)$ for the recorded origin
offset. The block certificates verify one list of orbit triples,
including actual seeds and the colour sum for each. Powers $i,j,k$
at the vertices change the three colours by $i-j,j-k,i-k$.
For prescribed inputs use one solution and its common translates.
Each projection covers the three required cells once.

For orbit 23, \texttt{endpoint.inc} verifies one cell per ordered
pair of 90 targets and 90 sources, and a seed whose first and
output cells share their target. Under simultaneous right action,
the second and output sources trace the graph of a fixed-point-free
involution $\phi$. Partition its 45 pairs into thirds. The middle
action on the first source and second target gives a regular
bipartite graph by transitivity. Number the targets using a perfect
matching to sources. The commuting vertex actions now realize
$(i,j),(j,k),(i,\phi(k))$ for all $i,j,k$. Use target trit minus
source trit, common translation of the three vertex trits and
a Latin square of order 30 within classes. The final permutation
preserves classes.

The square subgroup of $V$ has order 16 and exponent dividing
eight. The same four stabilizer counts as for $Fi_{22}$, computed
in \texttt{cfast.h}, give common image dimension within each row,
projection dimensions at most six and pure dimensions at most
four. Apply Lemma~\ref{all:aff} with $n=10$.
\end{proof}

\subsection{The Fischer group of degree 31671}

\begin{lemma}\label{all:biset}
Fix a product seed. Use vertex groups $H_i$ of order $h$ and
subgroups $L_i$ of order $l$. For each edge suppose the seed
stabilizer $P$ in $H_i\times H_j$ has order $s$. Let it act on
$L_i\backslash H_i$ and $L_j\backslash H_j$ on the right.
Suppose point stabilizers at each end are constant, say $J_i,J_j$
of order $q$, with trivial intersection. These groups can depend
on the edge. Put $m=hq/(ls)$, $D=P/(J_iJ_j)$, $b=s/q^2$.
If on one edge $D$ or $D\times C_m$ admits a complete mapping,
there is a full list of free $L$-cells in the three $H$-orbits.
\end{lemma}
\begin{proof}
Cells correspond to diagonal $P$-orbits of the two right sets.
Their stabilizers in the small groups conjugate into
$J_i\cap J_j$, so they are free. Each end has $m$ constituents
isomorphic to $P/J_i$ or $P/J_j$, with effective states in $D$
after collapsing classes of size $q$. For fixed constituents
the cells are indexed by the difference $uv^{-1}$ of effective
states. This invariant takes all $b$ values, the exact orbit
count by freeness.

Take the specified edge to be 23. Select a simultaneous transversal
at vertex 1 of the two constituent partitions by bipartite matching.
For each selected state the cells on 12 and 13 are indexed by the
effective states, including constituent, at 2 and 3.

Represent the cells on 23 by a list of pairs of effective states
$(i,u),(j,v)$ regular of degree $m$ on both sides. If $D$ admits
a complete mapping take $u,v,uv^{-1}$ bijective at each $i,j$.
Otherwise take both states and $(i-j,uv^{-1})$ bijective and
translate $i,j$ together in $C_m$ in all ways. In either case
each $i,j,uv^{-1}$ occurs once. At 2 and 3 lift by simultaneous
transversals of the two effective partitions of class size $q$.
This preserves cells on 23 while transferring degrees to the
effective states for 12 and 13. Split the resulting regular
bipartite multigraph into $m$ perfect matchings and assign one
to each transversal state at 1. Lift states to vertex changes.
\end{proof}

\begin{proposition}\label{all:fi23}
For $S=Fi_{23}$, $F_4(S),F_6(S)$ and $\mathcal R(S)$ hold.
\end{proposition}
\begin{proof}
Use the degree-31671 action and maximal program 1.
The program \texttt{fi23} checks transitivity and a central
involution $a$ in the subgroup with subdegrees $1,3510,28160$.
The image on 3510 letters reaches $\abs{Fi_{22}}$ by the
transversal test, so with $a$ the subgroup is the full stabilizer
$H=2.Fi_{22}$ of order 129123503308800. A near conjugate is
distinct and commutes with $a$, while a far conjugate has product
of order three with $a$. Thus $H=C_S(a)$. A commuting triangle
exists by the fixed point test and a far triangle in $S_3$.
In this and subsequent actions of point stabilizers, three points
in the indicated relations give a seed by $g_i^{-1}g_j$ for
transports $g_i$ from the reference point. Each subdegree $r$
contributes $r\abs H$ elements.

For far $b$ put $w=ab$ and $P=C_S(a,b)=H\cap wHw^{-1}$ of
order 4585351680. Choose representatives $h_i$ of $H/P$ with
$h_{i^*}=h_i a$ since $a$ centralizes $P$ and is outside it.
The expressions $h_i p w h_j^{-1}$ are unique by the intersection
formula and $[P,w]=1$. Inputs $(i,j,p),(j,k,q)$ give
$(i^*,k^*,pq)$ since $w^2=awa$. Latin variation of the indices
gives full lists for label group $P$. Use the admitted groups
$H,P$ directly for four and six. Both have orders divisible by
twelve.

For the inverse-closed near part use Lemma~\ref{all:biset}
with $L=\langle a\rangle$. Here $s=36787322880$ and the two
kernels of order two are the distinct central involutions in
the two-point stabilizer. Both $m=3510$ and $b=s/4$ are even,
so $D\times C_m$ admits a complete mapping by Hall--Paige.
Use Lemma~\ref{all:four} with $J=H$.
In $H/L$ the permutations in \texttt{free9.cert} strip down the
same chain and generate an elementary abelian group of order nine
acting freely on the near targets. Its preimage $U$ is a direct
product of $L$ with a Sylow three-subgroup by centrality.
Every conjugate meets the near stabilizer exactly in $L$.
With $U$ in place of $L$ the kernels are unchanged and $m=390$.
Thus there is a list of free $U$-cells for residual use.

There is no outer grade or central kernel. With any far or inside
position the order supplies six. Otherwise, for even $K$ use
multiplicity three on $K$ and take the cell lists along the
permuted paths. Each fixed pair, quotient and tuple of cells occurs
three times. Apply Lemma~\ref{all:divide} with ternary dimension
$2d$ in the vertex's own coordinates, filling unused coordinates
by Latin squares. For $K=1$ at five use all ten triples similarly.

For $K=1$ at eight use the 24 triples of \texttt{tri.rows} and
the two tetrahedra. Each cross pair gets three sums. Each internal
pair gets two on ordinary occurrences and the remaining sum shared
between its faces, per cell. Choose internal forms first, with
only two face constraints since each ordinary triple has just
one internal pair. Cross forms have at most three constraints.
For bits inside a tetrahedron use identical seeds in increasing
directions on all faces. Join face rows along equal pair cells.
Each component has the same count $r$ on each face by the list
bijections, hence $6r$ edges. Across 12 the first two faces match
row for row and across 34 the other two match likewise. Thus
the seed parity constants cancel in pairs. Assign opposite bit
differences on each edge satisfying the row equations by parity
correction. Both common bit translates times the independent
ternary fillings exhaust the assigned halves of the thirds.
\end{proof}

\subsection{Free cells on five and eight points}
Use an inverse-closed sector partitioned into free double cells for
$C_3$ or $C_6$ with a fixed list of product seeds. Write the list
as outgoing cells $X,F(X)$ and base $D(X)$, the relative product.
Fix reference elements, inverse references on reversal. Use
endpoint shifts, exchanged by reversal. In each prime coordinate,
differences of shifts on a seeded triangle satisfy a signed
equation with known constant. Conversely a solution gives by
common translation all labels with these differences exactly once.
On a star we may instead prescribe just the apex shift on both
spokes, transported by the seed. Any prescribed base difference
then works by varying the other two shifts together. Use independent
products for trits and bits. Write $F$ also for transport of
sections, one value per cell, by the cell permutation and the
apex translations. It commutes with constant translations.

\begin{lemma}\label{all:sixstate}
Under these hypotheses five points can be filled, and for $C_6$
eight points can also be filled.
\end{lemma}
\begin{proof}
On the faces of a tetrahedron assign distinct trit differences to
the two uses of each pair and cell. Process rows in any order.
With first shift zero the other shifts $u,v$ avoid at most one
line of each form $u=c,v=c,u-v=c$ from earlier rows. These
cover at most seven of nine choices.

At five add apex 0, using the missing difference on every base.
Orient the bases $12,34$ and all four from $\{1,2\}$ to $\{3,4\}$.
Use spoke trits $(t,Ft)$ and $(Ft,F^2t)$ on the first two
for any section $t$. In each input cell the remaining two trits
at 1 and 2 correspond under $F$ to the remaining two at 3 and 4.
Fill this two by two array by a Latin square if the omissions
agree, otherwise by the common allowed trit off diagonal and
the remaining allowed trits on the diagonal. For $C_6$ the bits
are unrestricted here. For each row take the four triples
$(a,b,a+b)$ of bits at the three corners. They give every pair of
bits once on every side.

At eight take all triangles in $01234$ and $01567$, and three
copies each of
\[
025,\ 036,\ 047,\ 126,\ 135,\ 147,\ 237,\ 245,\ 267,\ 346,\ 357,\ 456.
\]
Each pair occurs six times. On tripled triangles avoiding 0
add to one trit solution all three multiples of the cyclically
directed homogeneous solution $(1,1,1)$. On $1234$ and $1567$
use the tetrahedron assignment, putting each missing difference
on the corresponding base through 0. On the three tripled bases
through 0 use all three differences in an order specified below.

Write $B=1$, $U=(2,3,4)$, $V=(5,6,7)$ indexed cyclically.
Direct the two cycles, verticals $U_iV_i$ and edges $U_i B,B V_i$.
On the $U$ cycle choose initial spoke trits $s_i=d+\epsilon i$,
with sign constant on each $F$-cycle of cells, so that $Fd-d$
differs from $\epsilon$. On a loop choose the sign accordingly.
Otherwise choose $d$ successively, avoiding one value per step
and at most two at closure. Thus $s_i,Fs_{i-1}$ differ and the
third values $t_i$ run through all trits at each cell.

Use $Fs_i$ on the $V$ cycle, $t_i$ on both $U_i B,B V_i$,
and $s_i,Fs_{i-1},t_i$ on each vertical. Transport gives each
trit twice at every spoke. Lift $s_i$ arbitrarily to six-state
sections $S_i$, using $F_6S_i$ on the other cycle. On the first
two vertical occurrences use $S_i,F_6S_{i-1}$ with their bits
flipped. This gives both bits for these spoke trits, and leaves
their base bit differences free, as also on the two cycles.

The rows of the two cycles and of the first two vertical
occurrences are the only ones free at the base. All other rows are
ordinary, including those on the triangles through $0$ and $B$ and
on the third vertical occurrences. On them use bit differences, opposite
to the partner with the same physical pair, cell and trit
prescription. Each partnership has size two by the counts above.
Join ordinary rows by these partnerships, leaving a loose end
for any partner free at its base. Free pairs can be assigned
directly. In a component with a loose end solve all row equations
by assigning non-tree edges first, then solving towards that end
on a spanning tree.

On 25 put the ordinary vertical occurrence on the difference
leading through 245 across 24 to 124. This is possible per cell
since the list projects bijectively and the three copies correspond
bijectively in trits. Likewise on 47 go through 147 across 14
to 124. Complete the vertical orders arbitrarily.

In a component without loose ends denote counts by face names
in brackets. Comparing partners on $45,46,26,27,37,35$ gives
\[
 a=[245]=[456]=[346],\quad
 b=[126]=[267]=[237]=[357]=[135],\quad c=[147].
\]
Each ordinary vertical partners on its spokes with the corresponding
$B$ stars, and on its base with the other tripled face there. Thus
$[012]=[015]=[013]=[016]=a$ and $[014]=[017]=c$.
On 14 and 17 we obtain
$[124]+[134]+c=c$ and $[157]+[167]+c=c$.
The choices at 25 and 47 now force $a=c=0$ since both lead to
124. On 24 and 56 we have $[234]=a$ and $[156]+[567]=a$.
On 57 this gives $b=[157]+[567]=0$ and on 23 we have
$[123]+[234]=b$. All counts vanish, a contradiction.
\end{proof}

\begin{lemma}\label{all:circle}
For free $C_3$-cells as above, eight points suffice if $F$ has
even cycles with trivial trit transport around each. Alternatively
suppose the sector splits into inverse-closed parts red and blue
with full lists of types red-red-red, blue-blue-blue and
red-blue-red in spoke, spoke, base order. Then five and eight
points both admit fillings.
\end{lemma}
\begin{proof}
Alternate red and blue on each cycle and transport a distinguished
trit consistently. Use $\infty$ and the residues modulo seven.
Develop all starters by seven translations. On $(0,1,-2)$,
with spokes from 0 and base from 1, take two difference copies
for red input and three for blue. As before, three consistent
copies exhaust each difference. The steps $1,-2,-3$ represent
all unordered finite directions.

At infinity use the two nondistinguished apex trits for red inputs
and the distinguished one for blue, transporting to the other
spoke. This exhausts spokes since incoming and outgoing uses
have opposite colours. For each base cell precisely one difference
is missing across steps $1,-2$ since the cell and its predecessor
have opposite colours. Step $-3$ lacks one more exactly for red
preimage under $D$. Thus the available infinity triangles on this
base take precisely these missing differences, with leaves 0
and the corresponding step.

In the split case use two finite copies on red, three on blue
using the homogeneous lists. Each red cell lacks one difference
in each direction. At infinity use the mixed list with all three
apex trits and assign the three omissions at its base. For five
concatenate the homogeneous lists and use Lemma~\ref{all:sixstate}.
\end{proof}

Here are two ways to obtain the cycle condition in a self-paired
$H$ double coset with $A\lhd H$ of order three. Write $r$ for
the subdegree and $s=\abs H/r$. Throughout require the complete
mapping in Lemma~\ref{all:biset}, including with any auxiliary
factor. All auxiliary groups used below have admitted factors.

First suppose the targets $xH$ correspond to distinct conjugates
$xAx^{-1}$ commuting with and distinct from $A$. Suppose an
involution $w\in H$ exchanges two targets with $z=wx$ and
$y=x^{-1}z$ in the same double coset, and the orbit of this
ordered pair supplies a perfect matching. Take $a_i$ realizing
the targets in matched pairs with $a_{i^*}=a_iw$. In
Lemma~\ref{all:biset} take $L=A$. The two kernels are the two
axes, $q=3,m=r,b=s/9$. At the leaves the effective partitions
for $y$ agree since $y^2=1$, and those from $x,z$ agree since
$x^{-1}Ax=z^{-1}Az$. Use the same simultaneous transversal
$T$ with fixed representatives at both leaves. For a pair $b',c'$
in matching $i$ use spokes
$a_i x(b')^{-1},a_{i^*}x(c')^{-1}$. These are the fixed
references indexed by $i,T$ and have base $b' y(c')^{-1}$.
Thus $F$ switches matched targets with zero trit shift.

In a central double cover use the unique order-three lifts and
lift $w$ in the cover. Its square may be the central involution
$u$, also central in any enlargement considered here. The two
effective partitions still agree in pairs. Choose $T$ modulo
$u$ then take paired representatives differing by $u$. This works
since $u$ acts freely on each effective set, whose stabilizers are
of odd order. Replace $c'$ in the second reference by $c'u$
if $a_iw=a_{i^*}u$. This permutes its indices and still gives
zero apex shift.

Second suppose $A$ acts freely on the targets, and the graph
on its orbits joining orbits with adjacent representatives
admits a perfect matching. Here adjacency means that the relative
element is in the same double coset. Fix $y$ in it. For each
matched pair fix adjacent targets. In either order choose
representatives $x,z$ with $z=xy$ by right multiplication.
With $q=1,m=r/3$ take the $m$ perfect matchings of representatives
$b' y(c')^{-1}$ on $A\backslash H$ from Lemma~\ref{all:biset},
one per ordered pair. Use $x(b')^{-1},z(c')^{-1}$ on the
spokes. They exhaust cells since $A$ acts freely on targets.
Relative to the fixed target per orbit both apex trits are
zero and $F$ switches matched orbits. A graph of even order
$m$ and minimum degree at least $m/2$ suffices. Otherwise two
unmatched vertices of a maximum matching have together at most
two edges to each matched pair, a contradiction.

\subsection{Lyons}

\begin{lemma}\label{all:halves}
Let $X=HxH$ be inverse closed with even subdegree $r$.
Take $x,z,y=x^{-1}z$ in $X$. Suppose the $H$-orbit of
$(xH,zH)$ contains an oriented matching covering all $r$
targets, some $g\in H$ has only even cycles there, and
$P=H\cap yHy^{-1}$ admits a complete mapping. Then $X$
admits a full list and fillings at four and six.
\end{lemma}
\begin{proof}
Call a half flexible if it has representatives $byc^{-1}$ with
each member of $H$ appearing $r/2$ times in each column $b,c$.
This survives inversion or changing $y$ within $X$. For such a half
split the graph of representatives, which is regular of degree
$r/2$, into perfect matchings, one for each of the $r/2$ target
pairs $(a_i xH,a_i zH)$ of the oriented matching.
The spokes $a_i x b^{-1},a_i z c^{-1}$ exhaust the labels over
the respective complementary sets of targets.

Colour the targets alternately on the $g$-cycles. Colour a label
by the sum modulo two of the colours of its target and the target
of its inverse. From here on $i$ runs over $r$ values. Choose $a_i$
simultaneously representing all $r$ targets for $x$ and for $z$ by
matching the coset partitions. To prescribe
either colour independently on each spoke we need colours
$u_i,v_i$ on $b x^{-1}H,c z^{-1}H$ after subtracting target
colours. Both sequences are balanced.

Set $\theta(p)=y^{-1}py$. Choose representatives $b_j,c_k$
modulo $P,\theta(P)$ respectively in consecutive pairs under
left $g$, using the targets of $y,y^{-1}$. For $p,q,pq^{-1}$
bijective on $P$, use all pairs $b=b_jp,c=c_k\theta(q)$.
Then $byc^{-1}=b_jpq^{-1}yc_k^{-1}$ exhausts $X$ exactly once
by target, source and middle parameter. For each $p$ the two
colour partitions are balanced by the paired representatives.
In each colour block use one disjoint perfect matching per
$i$ requesting that block, possible since at most $r/2$ ask.
Over all $p$ these exhaust exactly the requested spoke halves.
Each $b,c$ occurs $r/2$ times individually on the used edges
and on the unused ones, giving a flexible remainder. Both colour
halves themselves are flexible since the base colour depends
only on $j,k$ with half the neighbours of each colour.
Without restrictions use $r$ matchings per $p$ for a full list.

At four prescribe the two spoke halves on one face. Direct the
remaining flexible bases cyclically around that face, filling
through the fourth point with complementary target sets. At six
use the inner triangles $(i+3,i,i+1)$ modulo five. The diagonals
occur twice and receive opposite colours, invariant under
inversion. Complete each side $i,i+1$ through the sixth point,
again cyclically.
\end{proof}

\begin{proposition}\label{all:ly}
For $S=Ly$, $F_4(S),F_6(S)$ and $\mathcal R(S)$ hold.
\end{proposition}
\begin{proof}
Use the $3A$ cyclic subgroups (axes), $H=N_S(A)=3.McL.2$
of order 5388768000. The multiplier and outer group are trivial.
From \cite{orbital} at $Ly/3.McL.2$ take subdegrees $r$,
stabilizer orders $s$ and common-neighbour counts $c$ within
the relation.
\[
\begin{array}{c|rrrr}
r&15400&534600&1871100&7185024\\
s&349920&10080&2880&750\\
c&90&38985&366255&5373398
\end{array}
\]
Distinct subdegrees give self-pairing and positive counts give
seeds. Take an involution $t$ centralizing $A$, with
$J=C_S(t)=2.A_{11}$. Its image in $McL$ has centralizer order
40320 \cite[p.~100]{atlas}. Commutation modulo the central
three suffices by uniqueness of the involution lift. Thus the
centralizer in $J$ of a generator of $A$ has order 120960.
It projects to a single 3-cycle since two or three disjoint
cycles have too small a centralizer even after doubling.
Conversely all single cycles are conjugate and lift uniquely
at order three. Hence axes commuting with $t$ are triples,
and $H_0=H\cap J$ has order 241920 and index 22275 in $H$.
In this double cover two disjoint transpositions lift together
to order four and four to order two by the central sign on
interchanging disjoint transposition lifts.

In $J$ take $D_j$ sending $A$ to triples meeting it in $j=2,1$
letters respectively. These $H_0$ double cosets have subdegrees
24 and 84. Products of projected generators have orders two
or three for $j=2$ and five for $j=1$, so the two $H$-orbits
are distinct and noncommuting. In degree 15400 the normal
three-group $A$ fixes a point and hence all points, giving
commuting axes. The bounds $22275\cdot24,22275\cdot84$ on the
other two orbits must therefore be equalities. By counting each
corresponding sector is the disjoint union of $h_iD_jh_k^{-1}$
for representatives of $H/H_0$.

Apply Lemma~\ref{all:halves} within $J$. The stabilizers of orders
10080 and 2880 have noncyclic Sylow two since $J$ has no element
of order 32. An eight-cycle outside $A$ times a transposition on
$A$ has only even cycles here. With the intersection fixed, pair
the eight outside letters for $j=2$, or pair the 28 outside pairs
disjointly within the factors of a one-factorization for $j=1$.
These adjacencies lie in one orbit in each case by unused letters,
and the neighbours meet in $j$ letters. Extend by Latin variation
of indices. Use 22275 objects in the residual construction, with
trit differences between equal thirds of the objects in the odd
case at eight. For zero use the four-point construction within
each third.

The near action of degree 15400 is primitive. Its stabilizer
modulo $A$ is the maximal subgroup $3^{1+4}:4S_5$ of $McL.2$
\cite[Section~8.13]{ctbl}. The far stabilizer order 750 excludes
commuting axes by divisibility by nine. In $J$ take three disjoint
triples $A,B,C$. An involution $w$ fixes $A$ and swaps $B,C$,
lifting the three exchanges and one transposition on the remaining
letters. For $x$ taking $A$ to $B$, $x^{-1}wx$ is near. The
orbital of $(B,C)$ on near neighbours is symmetric, connected
by primitivity and vertex transitive of even order.

Recall why such a graph has a perfect matching. For degree $k$
a smallest shore of a minimum cut has disjoint or equal translates
by submodularity, since it has at most half the vertices. Its
stabilizer acts transitively there, giving constant positive
external degree. For shore size $l$ the boundary is at least
$l$ and at least $l(k-l+1)$, hence at least $k$. Counting edges
from odd components after deleting vertices gives Tutte's condition.

Lift a permutation of shape $4,2,2,2,1$ with $A$ the fixed letter
and a two-cycle. Its fourth power is $t$ since its square projects
to a double transposition. A fixed near axis would commute with
$t$, hence be a triple. All invariant triples contain the fixed
letter and no distinct one commutes with $A$. This gives only even
cycles. The stabilizer of order 349920 has noncyclic Sylow two
since $McL.2$ has no element of order 32. Apply
Lemma~\ref{all:halves} and the commuting construction of
Lemma~\ref{all:circle}, with $s/9$ even.

The far stabilizer acts by signs on both axes with image symmetric
under exchange. Its order 750 excludes image of order four, so
any involution centralizing the first axis centralizes the second.
In its centralizer both would be triples and hence commuting or
intermediate. Thus $t$ has no fixed far target, nor does $A$.
Use Lemma~\ref{all:biset} with $L$ of order two, three or six
in $A\times\langle t\rangle$, with $q=1$, $m=7185024/\abs L$
and $s$ both even. For two use Lemma~\ref{all:four} with $J$
there taken to be $H_0$. For six use Lemma~\ref{all:sixstate}.

When $d=1$ these near and far constructions work with $H\times K$
since the action is unchanged and $s$ gains a factor $\abs K$.
Indeed the component action splits off $S$ since it is inner and
centreless. For $d\ge2$ an inside or intermediate position
supplies three and $K$ supplies two. Otherwise take multiplicity
three and the free cells for $A$ on every path, using also
the commuting construction for the near part. Apply
Lemma~\ref{all:divide} with ternary dimension $d$.
\end{proof}

\subsection{The first Conway group}
\begin{proposition}\label{all:co1}
For $S=Co_1$, $F_4(S),F_6(S)$ and $\mathcal R(S)$ hold.
\end{proposition}
\begin{proof}
Use the binary representation of dimension 24, maximal program
2 for the axis action. Two-power orders are at most 32 by
unipotence. At four and six take the involution centralizer
$H=2^{1+8}_+.O_8^+(2)$ of order 89181388800. The exterior
subdegrees in \cite{orbital} at this stabilizer are
\[
270,\ 12600,\ 34560,\ 60480,\ 491520,\ 573440,\ 2419200,\
4838400,\ 12386304,\ 25804800.
\]
Each has positive self-intersection. Use the central involution
in Lemma~\ref{all:biset}. For commuting involutions the two
kernels are distinct, $q=2,m=r,b=s/4$, otherwise
$q=1,m=r/2,b=s$, with $s=\abs H/r$. In either case $b$ is
even. Only $r=270$ could give odd $m$, and then the stabilizer
has two-part $2^{20}$ with noncyclic Sylow two. Thus each
inverse-closed sector admits Lemma~\ref{all:four} with $J=H$.

For five and eight use $H=3.Suz.2$ of order 2690072985600,
the full normalizer of its unique normal axis $A$ of order
three by maximality. Its centralizer $H_0$ of index two follows
from the inversion test. The exterior subdegrees at $H$ and
the corresponding ones at $H_0$ from \cite{orbital} are
\[
\begin{array}{c|rrrr}
H&5346&22880&405405&1111968\\
H_0&5346,5346&45760&405405,405405&2223936
\end{array}
\]
Indeed a parent splits into one, two or four equal parts by the
two index-two choices, forcing the assignment. All parent parts
have positive self-intersection.

For $d=1$ use full preimages under the action onto $S$ since
the outer group is trivial. The action kernel centralizes $L$
by perfection. The centre of $L$ has order at most two by the
multiplier and is central in $G$. Lift axes uniquely at order
three in $L$. Targets are unchanged, and stabilizer orders gain
the kernel factor. For each split pair both halves are self-paired
with all products by the rank-eight matrices at $H_0$. Apply
Lemma~\ref{all:biset} in the preimage of $H_0$ with shift $A$.
The kernel size $q$ is constant within a parent by normality
and self-pairing, one or three with distinct axes in the latter
case. The downstairs stabilizer has order $\abs H/(2r)$ with
two-part $2^{12}$ or $2^{13}$. Its Sylow two is noncyclic by
the exponent bound, unchanged by factoring out odd kernels.
The lifted quotient surjects onto this quotient. Thus
Lemma~\ref{all:circle} applies in its split form.

In degree 22880 \texttt{coco} verifies commuting axes and a
swapping involution as in the commuting construction. It checks
connectivity of the paired orbital by closing the equivalence
under generators. The matching follows as for $Ly$, and downstairs
$s=117573120$ with $s/9$ even. Use the central variant when
necessary. In degree 1111968 a noncommuting example has more
than 405405 distinct neighbours under $H$, identifying the
orbit. The induced graph on the 370656 axis orbits has minimum
degree at least $(798520-2)/3$ by the self-intersection, more
than half its order. Use the free action construction with
downstairs $s=2419200$.

For $d\ge2$ use unsplit parts. With an inside position the order
supplies six. Strip quotient potentials, keeping inside entries
fixed. Exterior tuples are double cosets under the outside product
of copies of $H$, with noncyclic Sylow two, so full lists lift
by \cite[Lemma~16]{P2}.

With all positions outside take formal multiplicity three and
apply Lemma~\ref{all:biset} after stripping, in $L$ with the
full preimage of the product of the $H$'s and the unique odd
lift of the product of axes. Each stabilizer projects onto
the product of coordinate stabilizers with central kernel.
The constant point stabilizers are the unique odd lifts of the
two products of coordinate kernels, since a conjugate of a
lift of order three is again the unique such lift. They intersect
trivially with common order the product of the local $q$'s,
constant along each row. The effective group surjects onto
a coordinate quotient with two-part at least $2^9$ and
noncyclic Sylow two. Restoring potentials gives the same physical
partitions in each occurrence since stripping only conjugates
and permutes the vertex groups and their shifts. Apply
Lemma~\ref{all:divide} with ternary dimension $d$.
\end{proof}

\subsection{Harada--Norton}
\begin{proposition}\label{all:hn}
For $S=HN$, $F_4(S),F_6(S)$ and $\mathcal R(S)$ hold.
\end{proposition}
\begin{proof}
At four and six use the maximal subgroup $2.HS.2$ of order
177408000, the centralizer of its central involution $c$.
The subdegrees in \cite{orbital} outside are
\[
1408,\ 2200,\ 5775,\ 35200,\ 123200,\ 277200,\ 354816,\ 739200,
\]
all with positive self-intersections. Use the involution argument
of $Co_1$ with the same formulas for $m,b$.
Both are even except possibly at 354816, where commuting gives
$b=125$ of odd order, and 5775. There $c$ fixes every target
by centrality and odd degree. The stabilizer contains a Sylow
two of the centralizer. Modulo $c$ this contains a conjugate of
$2^4$ by $HS\ge M_{22}\ge 2^4:A_6$ \cite{atlas}. Removing the
other kernel loses at most a factor two. This suffices for
complete mappings, and Lemma~\ref{all:four} applies.

For the residual jobs use degree 1140000, maximal program 1.
The point stabilizer $T=A_{12}$ is identified by comparing its
462-orbit with bipartitions into sixes. The even generators are
transitive on ordered five-tuples and Schreier words attain 2520
on the remaining seven letters. This gives the entire stabilizer
order by transitivity of the ambient action. Fix five letters
$I$ with pointwise stabilizer $V=A_7$ and set stabilizer
$H=(S_5\times S_7)\cap T$ of order 302400. In zero-based
notation the tuple words of \texttt{free5.h} used in
\texttt{freemax.h} induce $(0\,1\,2),(0\,1),(2\,3),(3\,4)$
on $I$. Conjugating $(0\,1)$ by powers of the first cycle
gives $(1\,2)$, completing the adjacent transpositions.
Together with $V$ these words generate $H$. Write $W_5,W_2$ for
the preimages of a five-cycle group and a transposition group
in $H/V$.

The verifier relabels both generators to group words, adjusting
to fix the base point. The induced automorphism of $T$ comes
from a permutation of twelve letters and acts accordingly on
the unique 462-orbit. Indeed the bipartition stabilizer is
self-normalizing, its blocks recovered as the orbits of its last
nontrivial derived group $A_6\times A_6$. Six tested bipartitions
distinguish all letters without any nonzero simultaneous bit
translation preserving the strings. The decoded permutation
is odd, hence outer since the full permutation centralizer is
trivial by the unique fixed point of $T$. Adjust by $T$ to fix
$I$ pointwise, obtaining $t$ with $t^2\in V$. The multiplier
is trivial.

Put $s=\abs{V\cap xVx^{-1}}$. A working cell consists of $a$
cells of size $2520^2/s$. The last column counts cyclic colours,
with two natural exceptions.
\[
\begin{array}{r|lcrrl}
s&\text{sector}&\text{group}&\#&a&\text{rule}\\\hline
1&u1&H&2626&14400&1\\
1&u2&H&572&7200&2\\
1&u4&H&124&3600&2\\
1&\text{reserve}&V&330805&1&1\\
2&m2&W_5&22172&25&2\\
3&\text{outside }T&V&3000&1&6\\
3&T&W_5&1&25&\text{matching}\\
10&\text{all}&V&53100&1&2\\
12&\text{outside }T&V&7800&1&6\\
12&T&V&200&1&\text{halves}\\
60&\text{outside }T&W_2&1980&4&3\\
60&T&V&600&1&6\\
360& &W_2&321&4&3\\
360& &W_2&18&2&3
\end{array}
\]
The verifier ranks cosets by base images and transported tuples
or sets on twelve letters. Remaining stabilizers reach the required
orders by Schreier words. An $H$-cell with stabilizer order $b$
contains $14400s/b$ underlying cells. The reserve takes eight
inversion- and conjugation-stable $H$-cells from the first family
and all other unused cells at $s=1$. The $W_i$ rows use both
endpoint actions on $V$-cells. The case $s=2520$ gives $H$.

The thirteen tables check both projections and output colours
by ranking actual products with intervening subgroup words,
allowing simultaneous vertex changes, outer conjugation and
triangle reorderings of seeds. In particular normalizing the
first input on the right also changes the second on the left
by the inverse multiplier. The sectors are inverse closed.
Conjugation by $t$ preserves classes, so all grades work since
$t^2\in V$. Local matching applies for unrestricted lists.

Six colours suffice directly. For three, at odd order fill the
zero part on each tetrahedron using identical lists on all faces.
For $a=4$ use the sum of endpoint bits modulo $V$, for $a=2$
use either numbering since both generators interchange the two
cells. The vertex changes add the sum of their bits. As for
$Fi_{23}$, matching across 12 and 34 cancels seed sums and
every component has $6r$ edges for $r$ rows per face. This
gives opposite bits. Use both complementary vertex solutions
when $a=4$, just one when $a=2$, then local matching in $V$.

For ordinary one- or two-colour rows the working stabilizers
have orders $1,2,4,10$. Take the order-nine group of two disjoint
triple cycles in $V$. It acts freely on targets by coprimality,
so Lemma~\ref{all:biset} applies with $q=1$ and either trivial
stabilizer or $m,b$ both even. This gives two trit coordinates
per endpoint also for graded products. At one colour and $K=1$
use instead a cyclic six in $V$ with trivial stabilizer and
Lemma~\ref{all:sixstate}.

In $T$ let $j=\abs{I\cap xI}$. Here $s=(j+2)!/2$ from common
support, so the exceptions have $j=1,2$. The partial bijection
on $I$ determines the $V$-cell since signs of the completing
permutations can be corrected together on at least two common
unused letters. Thus $t$ fixes each such cell. At $j=1$ both
five-cycles act freely on the respective matched letters and
combine all 25 cells. The subgroup $A$ generated by a product
of two disjoint three-cycles in $V$ acts freely on targets in
both exceptions. Stabilizers are supported on three or four
letters, including for $W_5=V\times C_5$ since its stabilizer
still has order three. The subdegrees are $4200,210$ respectively.
Use Lemma~\ref{all:biset} with $q=1,m=r/3$ even and $s=3,12$,
giving one trit per endpoint.

For $d=1$ enlarge the working subgroup to all pairs of a transport
in its corresponding grade and $k\in K$. Subdegrees are unchanged,
stabilizer orders gain $\abs K$, and freeness persists. At $j=2$
the two inverse-closed halves have the Boolean AND table for
increasing products. This gives the two homogeneous and the
red-blue-red spoke lists (red zero), using inversion and reordering.
Apply Lemma~\ref{all:circle}.

At $j=1$ adjacency means the underlying five-sets meet in one
letter. Over each of 175 five-sets meeting $I$ in one letter
there are 24 targets. Over an $A$-orbit of $l$ such sets allocate
its $8l$ target orbits eight to each set, choosing representatives
there. The graph on five-sets is regular by transitivity and
nonempty by taking different letters in $I$ and four-subsets
outside meeting in one letter. Match its bipartite double cover.
Pair four allocated orbits at each set to the other four at
its matched image. This matches all 1400 target orbits. Use
the free action construction of Lemma~\ref{all:circle}. In this
construction normality of $A$ can be dropped since all point
stabilizers are trivial and the first trit is read by comparing
targets, with no conjugation of $A$ through the vertex group.

For several components use full lists whenever the inside or
a colour supplies three. Otherwise use multiplicity three and
Lemma~\ref{all:divide} since at least two trits are available.
For a single ordinary two-colour position, or a single ordinary
one-colour position with even $\abs K$, the formal order is
even and the same multiplicity-three argument uses the two
trits at that position. The one-colour case with $K=1$ was
handled by Lemma~\ref{all:sixstate}. This exhausts the residual cases.
\end{proof}

\subsection{Exchanging two orbits and the largest Fischer group}

\begin{lemma}\label{all:exchange}
Let $A\lhd H$ have order three. Let $X,Y$ be self-paired double
cosets with subdegrees $r,s$ divisible by six, $s\ge r+6$,
and stabilizer orders $p,q$. On $X$ the two distinct axes
commute and belong to each other's vertex groups. On $Y$ the
action of $A$ on targets is free. Suppose $p/9$ even and the
$Y$ stabilizer admits a complete mapping. Suppose one ordered
$H$-orbital of relative type $Y$ on $X$ targets supplies a
matching covering all targets, and the $A$-orbits on $Y$ targets
admit a perfect matching with both relative types $X,Y$ available
for each matched pair, possibly on different representatives.
Then $X\cup Y$ has a list on free $A$-cells with the cycle
condition of Lemma~\ref{all:circle}.
\end{lemma}
\begin{proof}
Put $S_0=A\backslash H$. Above one fixed target in each $Y$
target orbit the cells are indexed by $b\in S_0$ via $xb^{-1}$.
For an $X$ target the same indices are taken modulo right
$x^{-1}Ax$, in triples. For a $Y$ base $y$ the complete mapping
of its stabilizer gives, between any two constituent indices,
a bijection covering the $q$ cells as in Lemma~\ref{all:biset}.
Number both sets of constituents by the same cyclic numbering
of the $s/3$ target orbits, using inverse targets at the other
end. Each cyclic step gives a perfect matching on $S_0$.
Choose $r/6$ steps disjoint from their negatives of order greater
than two, possible by the bound on $s$. Use literal reversals
on the negative steps with $y^{-1}$, which interchanges the
constituent indices. A change of base representative only right
translates the two columns.

Group matched $X$ pairs into threes with representatives
$a_i x,a_i z$ from the single orbital, $x^{-1}z=y$. For each
three project one selected step matching onto the triples for
$x,z$. Split the cubic bipartite graph into three perfect
matchings, one per pair. For each original edge $b,c$ use
$a_i xb^{-1},a_i zc^{-1},byc^{-1}$. Use literal reversals
for the opposite step. This exhausts $X$ spokes with transpositions
and mutually inverse apex transports.

Use $r/6$ matched pairs of $Y$ target orbits for relative type
$X$, the rest for $Y$, taking both directions with the same
chosen targets. If a representative carries the first target to the
translate of the second by $a\in A$, a representative of the inverse
double coset, which is the same one, carries the second to the
translate of the first by $a^{-1}$. Right changes realize either prescribed base
representative. For an $X$ base, Lemma~\ref{all:biset} gives
$r$ perfect matchings on effective states, each state a triple.
Group matchings into threes and distribute the three incidences
at each end independently to its three members, preserving cells.
This gives $r/3$ full matchings on $S_0$. Together with the
remaining $s/3-r/3$ matchings for $Y$ these cover precisely
the ordered transitions of the two kinds. The spokes exhaust
$Y$ cells in each role. Both apex readings are zero relative
to the fixed targets and cycles alternate between matched orbits.
\end{proof}

\begin{proposition}\label{all:fi24}
For $S=Fi_{24}'$, $F_4(S),F_6(S)$ and $\mathcal R(S)$ hold.
\end{proposition}
\begin{proof}
Use $Fi_{24}'.2$ on 306936 letters. The two standard generators
$c,d$ have orders two and eight with product order 29, hence
both are outer. The inner products $cd,dc$ generate $S$ since
$c$ interchanges them and adjoining it gives the full group.

Words centralizing $c$ have orbits $1,31671,275264$ and attain
the ordered noncommuting stabilizer order 14856539443200.
Thus they generate the point stabilizer by the order test. The
products with representatives of the other two orbits have
orders two and three, identifying points with distinct
transpositions. A commuting pair defines its product involution
and a noncommuting pair defines a line of three transpositions
and their cyclic axis.

Rank ordered pairs first by the first point and then by the
second under its stabilizer, using Schreier words. The chains
attain the required orders on the line together with 3240 further
letters, or on 3510 common neighbours in the commuting case.
There the product involution accounts for a kernel of order two,
retained at the next step just when it fixes the first point.
Its preservation of the computed orbits is checked. Group ranks
by both interchanges for unordered pairs and by both symmetric
groups of degree three for lines, using only rotations for oriented
lines. Divide accumulated lengths by two, six or three respectively.
No outside representative preserves the defining involution or
axis. The tests check inverse ranks and products by actual words.

At four and six the pair centralizer has order 258247006617600.
Its exterior subdegrees in orbit order $0,1,2,4,5,6,7,10,11,12,13,27$
are
\[
\begin{array}{rrrr}
1423319040&2767564800&389188800&88957440\\
123552&56320&7020&88957440\\
20500480&19768320&60825600&1216215
\end{array}
\]
Each has a self-product seed. Use the involution construction
as for $Co_1$, joining 4 and 10 for inversion. Only the last
has odd $m$, with $b=53084160$ of two-part 131072. The
pointwise stabilizer acts on 3510 letters with kernel of order
two and has index two in the set stabilizer, bounding two-power
orders by $4\cdot2048$. Hence the effective group has noncyclic
Sylow two and Lemma~\ref{all:four} applies.

At five and eight use the line normalizer $H$ of order
89139236659200 with orientation subgroup $H_0$ of index two.
The line subdegrees outside orbit 3 are
\[
\begin{array}{r|rrr|rrr|r}
i&0&1&6&7&8&14&16\\
r&327600&85293&318427200&1910563200&6448150800&3396556800&1432922400\\
i&23&24&33&34&41&63&64\\
r&41932800&72800&89557650&122821920&318427200&393120&1166400
\end{array}
\]
For each graph used below the program checks the relative orbit
by a transporter and a word in $H$. It bounds the component
stabilizer order from below using point stabilizer words, moves
to neighbours and the axis when passing to target orbits. A
bound exceeding $\abs H$ divided by the two-part of $r$ forces
even components. Otherwise the component count would be at least
that two-part by transitivity, also for $r/3$ vertices. Each
component is vertex transitive so has a perfect matching as
proved for $Ly$.

Apply Lemma~\ref{all:circle} with the free target action for
$0,7,14,16,23,33,34$, with $m=r/3,b=\abs H/r$ even.
For 63 use the checked swapping involution and commuting
construction, $m=393120,b=226748160/9$. Pair 6 and 41,
which are inverse, using both homogeneous products and
$6\cdot6$ meeting 41. The split proof works also here since
the finite directions are fixed and both infinity spokes read
outwards. Only the union needs inversion closure. The action is
free on targets, $m=r/3,b=279936$.

Split 1 and 24 into the self-paired $H_0$ parts numbered
$1,2$ and $24,25$ in the oriented action, with the same three
product tests. At 1 the action is free, $m=28431$ and the
effective group of order 522547200 has two-part 4096. It embeds
on the 3243 letters above, excluding cyclic Sylow two.
At 24 the axes commute, $m=72800,b=612220032/9$ is even.
For 64 and 8 use Lemma~\ref{all:exchange} with
$p=76422528,q=13824$. A single orbital is used on 64.
On 8 rotating a target within its axis orbit verifies both
relative types on the same graph edges. The stabilizer image
contains a tested Klein four.

The multiplier is three. An outer transposition commuting with
both defining transpositions normalizes $H,H_0,A$ and fixes the
listed types and orientation splits. For one component take
compatible pairs with $K$ as for $HN$. The targets and witnesses
remain, stabilizer orders gain $\abs K$, and effective groups
contain the inner effective groups with the same kernels on the
inner stabilizers. Thus noncyclic Sylow two persists wherever
used. For several components conjugate the second input back
by the first outer power. Each list on free axis cells works
in all grades. Use the inside contribution when present and
otherwise multiplicity three with $d$ trits by
Lemma~\ref{all:divide}. Five points in the single-component
constructions use Lemma~\ref{all:sixstate}.
\end{proof}

\subsection{The fourth Janko group}
\begin{proposition}\label{all:j4}
For $S=J_4$, $F_4(S),F_6(S)$ and $\mathcal R(S)$ hold.
\end{proposition}
\begin{proof}
Use $H=C_S(a)$ for $a$ of class $2A$, of order 21799895040
for $H$. By \cite[Sections~2.3--2.4, Table~2]{bray} the
subdegrees in order 2 through 20 are
\[
\begin{array}{rrrrr}
1386&110880&18480&63360&8110080\\
887040&3548160&3548160&21288960&42577920\\
7096320&7096320&113541120&340623360&56770560\\
340623360&681246720&990904320&1362493440&
\end{array}
\]
Order-three representatives give seeds on $D,D,D^{-1}$.
Combine inverse partners. At four and six apply
Lemma~\ref{all:biset} with shifts generated by $a$, $q=2$ on
commuting orbits 2 to 5 and one elsewhere. Both $m=rq/2$
and $b=s/q^2$ are even. Use Lemma~\ref{all:four} with $J=H$.

For the residual jobs use the binary representation of dimension
112 and the centralizer words and fourth representative of
\cite[Section~2.4 and Table~2]{bray}. The verifier \texttt{jreg}
closes an orbit of 4096 order-three subgroups under $H$. For
one such $A$, $\abs{N_H(A)}=5322240$ is already twice the
centralizer order in $S$ by the single class of threes in
\cite{atlas}. Thus $N_S(A)\le H$. Exterior cells for
$U=A\times\langle a\rangle$ are free since an intersection
would force normalization of the subgroup of order two or three.

A target fixed by $A$ represents an involution centralizing $A$,
hence in $H$ and commuting with $a$. These orbitals are
self-paired. A transporter interchanging the involutions gives
two order-three subgroups in their joint stabilizer. Conjugacy
there would adjust the transporter into $N_S(A)$, impossible.
Thus $9\mid s$ by Sylow conjugacy, forcing orbit 4. Elsewhere
use $U$ with the previous $q$, since all targets avoid fixed
points of $A$. Now $m=rq/6,b=s/q^2$ are even.

In orbit 4, $r=18480,s=1179648$. The code checks transitivity
of $N_H(A)$ on 1155 fixed targets by Schreier words and one
adjacency of relative type 4 there. Its ordered orbit gives a
regular bipartite graph and hence a permutation with all transitions
in that orbit. The 5775 other target triples also have a checked
permutation with adjacent representatives, by transporting the
neighbour list tested at one target by conjugating back to $a$.

For base $y$ in orbit 4 take $S_0=U\backslash H$ at each end.
In the two-point stabilizer the central involutions from the ends
are distinct. Divide by both, obtaining $D$ of order 294912.
On each $S_0$ divide by the opposite involution, which acts
freely since its conjugates differ from $a$. This loses no cells
since it acts trivially at the other end. The diagonal action
remains free since each original orbit contracts by four.
In each resulting state set, ordinary constituents are regular
and fixed-target constituents have stabilizer order three by
their target orbit lengths. The latter stabilizers are conjugate
on each side by transitivity of $N_H(A)$, acting on the left
and commuting with the right actions. In $H$ the normal two-group
has exponent four and quotient of shape $3.M_{22}.2$
\cite{atlas}. Its two-power orders are therefore at most
$4\cdot2\cdot16=128$ by the degree-22 action. The two-part of
$\abs D$ is 32768, so $D$ admits a complete mapping.

Group fixed constituents in threes and ordinary ones singly.
Between a group of $l$ copies of $L\backslash D$ and $k$ copies
of $R\backslash D$, $\abs L=l,\abs R=k$, project a complete
mapping $u,v,uv^{-1}$. The cells at fixed copies are indexed
by $Luv^{-1}R$ of size $lk$ by diagonal freeness. Assign first
copy indices by edge colouring the incidence graph between left
states and double cosets, splitting each double coset vertex
into $k$ vertices of degree $l$. Then colour between right states
and double cosets with specified first index, both of degree $k$,
for the second indices. This gives one matching exhausting those
cells. Latin variation of group indices gives
$5775+1155/3=6160$ matchings.

For each ordinary transition choose $x,z=xy$ by right changes.
Transfer one matching to the spoke partitions by simultaneous
transversals of pairs as in Lemma~\ref{all:biset}. Indeed
$xb^{-1}$ repeats exactly modulo right $x^{-1}ax$ at cell level.
For fixed transitions take threes with representatives
$a_i x,a_i z$ for common $x,z=xy$ and $a_i\in N_H(A)$.
These normalize $U$. Now spoke states are modulo the full
conjugate of $U$, in sixes by freeness. Transfer to pairs as
before, contract triples of pairs into sixes and split the cubic
bipartite graph into three matchings, one per transition. Use
$a_i xb^{-1},a_i zc^{-1},byc^{-1}$ as before. This consumes
all 6160 matchings exactly.

For one component use Lemma~\ref{all:sixstate} with $K$ adjoined
as direct factor to $S,H$ by the trivial multiplier and outer
group. The stabilizer orders gain $\abs K$, targets stay fixed
as sets and the exceptional effective group gains a direct factor.
For several components use the inside contribution or multiplicity
three and $d$ ternary coordinates, leaving bits unrestricted.
\end{proof}

\subsection{Thompson}
\begin{proposition}\label{all:th}
For $S=Th$, $F_4(S),F_6(S)$ and $\mathcal R(S)$ hold.
\end{proposition}
\begin{proof}
Use the binary representation of dimension 248, maximal programs
3 and 5 for $H=N(A)$ with $\abs A=2,3$ and $\abs H=92897280,
25474176$ respectively. The multiplier and outer group are
trivial. The following rows list exterior stabilizer orders with
exponents denoting frequencies, so each occurrence contributes
$\abs H^2/s$.
\[
\begin{array}{c|l}
2&1^3,2^{11},3,4,6^6,9,18,20,24^4,32,162,192,216,1512,2688,3072,344064\\
3&1^{107},2^{31},3^{25},4^{14},6^{22},8^4,9^5,12^3,16,18^2,24^4,27,42,48,\\
 &54^2,72,84,96^2,108,162,168,324,576,1944,2688,4374,17496
\end{array}
\]
The program \texttt{thverify} tests normalization and closes
probe orbits of sizes 270 and 1456. Schreier chains on the probes
attain $\abs H/\abs A$, with $A$ fixing them all. Matrix lifts
and all kernel choices thus enumerate $H$. To distinguish orbits
use binary traces of products with probes, invariant under choice
of generators by summing powers for threes. Refine by weighted
sums with weights verified invariant under the remaining stabilizer
and transported by the first transversal.

A mismatch on probes fixed by remaining layers excludes a prefix.
Count stabilizers by exact matrix intertwining or by joining two
partial conjugations with multiplicities and full matrix comparison.
The probe orbit itself gives the first length. Distinct invariant
keys and total indices $976841775,3562272000$ establish exhaustion
before using keys for relative orbits. In adjacency tests the
component stabilizer contains the target stabilizer, the axis
on passing to target orbits, and moves along edges. A larger
two-part than that of the vertex stabilizer forces even components,
certified by element orders or products of successive orbit lengths.
Passing to triples changes vertex stabilizers by an odd factor.

At four and six use the involution. In all 37 outside orbits
two targets have the required relative type after possible
interchange. Use Lemma~\ref{all:biset} with $q=2$ for commuting
axes and one otherwise. Here $m=rq/2$ is even, so either $b$
is odd or both are even. Combine inverse partners and use
Lemma~\ref{all:four}.

For the other action include any auxiliary direct factor $K$
in the one-component case. The 236 exterior orbits include
83 distinct inverse pairs. Now $q=3$ for commuting axes and one
otherwise since normalization by an order-three group implies
centralization. All cells are free and $m=rq/3$ is even except
at 231. For each distinct inverse pair the checked relative
type between the two sides is one of the two. Match the target
triples across the sides by regularity of this invariant bipartite
relation. Reverse the same targets to obtain the opposite base
type. Assign the $m$ base matchings in each direction as in
the free action construction of Lemma~\ref{all:circle}.

For self-paired noncommuting orbits other than $172,222,225,231$
use the same free action construction with even components,
including the separate move for 232. On commuting orbits 0
and 210 match actual targets in even components. For each pair
use representatives $u,v$ with fixed relative $y$, and $v,u$
with $y^{-1}$ in reverse. At each end take one simultaneous
transversal for spoke and base partitions into threes, retaining
exactly those representatives on reversal. Each of the $r$ base
matchings can use either reference by right translation of both
state columns and partitions. Give each ordered transition one
matching. Both spoke roles at each target now have identical
reference sets. Thus apex transport preserves the distinguished
trit and cycles alternate targets.

For the next cases we give a variant of Lemma~\ref{all:circle}.
Suppose besides an uncoloured list there are equal inverse-closed
parts $P,Q$ with lists for $PPP$ and each order of $PQQ$.
Take two finite difference copies of $PPP$ on $(0,1,-2)$.
On each mixed list put the missing difference on the $P$ cell.
Its two $Q$ differences are related by an affine bijection.
Each $Q$ cell and direction occurs twice. Greedily require
distinct values there, since each mixed row has two neighbours
at most, neither itself, each excluding at most one free trit.
Now only $Q$ lacks one difference per direction. At infinity
use $PQQ$ three times with all apex trits and the missing base
differences, one per direction. Develop by seven translations.
Use the uncoloured list at five.

At 222 and 225 the subdegrees $1061424,235872$ are divisible
by twelve. Even components on target triples suffice as before.
Otherwise the component count $M$ is divisible by four. Take
one component with stabilizer $J$. Every label has two component
indices from its target and inverse target. They vary independently
under endpoint changes. Stripping fixed transports gives a single
$J$ double coset with unchanged stabilizer order, since changes
preserving the two indices lie in $J$ at both ends. On the
checked seed the two outgoing targets at each vertex have the
same component by adjacency. Thus one strips and restores all
three indices independently, respecting cells by normality of
$A$. Split indices into halves, using $P$ for same half, $Q$
for different halves. Each requested sign pattern has two
complementary vertex half choices. Within each choice use
$J\times C_{M/2}$ for the vertex changes, the cyclic factor
translating the retained index. The edge stabilizer is unchanged
since both translations must be trivial. Lemma~\ref{all:biset}
applies to these pair actions with $m=r/6$ even. Both choices
together exhaust the requested parts.

At 231, $r=9477,s=2688$ before adjoining $K$. The orientation
subgroup $H_0=C_H(A)$ has index two, hence remains transitive
on the odd orbit. For oriented generators $x,y$ the products
$xy,xy^{-1}$ have orders three and two. Thus no stabilizer of
$x$ and the axis of $y$ inverts $y$. The two oriented orbits
are self-paired by the product orders. The checked triangle of
$x,y$ and the conjugate of $y$ by $x$ gives $PPP$, and reversing
one orientation gives each mixed pattern. A tested Klein four
in the oriented stabilizer of order 1344 suffices for all lists
including the uncoloured one, also after adjoining $K$.

Finally exchange 206 and 172 of subdegrees $13104,8491392$
by Lemma~\ref{all:exchange}. Here $p/9=216,q=3$ before
adjoining $K$. The first matching uses a single orbital of
relative type 172 with even components. In the second matching
only 2184 pairs need relative type 206, fixed before using the
proof, and the rest need type 172. On the 2830464 target triples
of 172 a stabilizer of order nine lies in $H_0$, giving two
equal halves. Write $B$ for the reference triple in right action.
The verifier gives $w$ outside $H_0$ and $d'$ inside it with
$(B,Bw)$ admitting 206 and $(B,Bd'w)$ admitting 172. The
stabilizer generated by $A$ and the target stabilizer fixes
$Bd'$, and $B\ne Bd'$, $B(d')^3=B$. Thus $Bh\mapsto Bd'h$
is equivariant with three-cycles preserving halves. Match the
halves by the regular $H_0$ orbital of $(B,Bw)$. Keep the
matching at 728 cycles on the second side and apply this
permutation there on all remaining cycles.

With $K$ adjoined the base group $D$ of order $3\abs K$ may
lack a complete mapping. For steps 1 through 2184 in the proof
of Lemma~\ref{all:exchange}, pair the step matchings into even
cycles. For odd $\abs D$ use its complete mapping per edge.
Otherwise take a complete mapping of $D\times C_2$ in difference
form. On alternating cycle edges use the rows of bit difference
zero and one respectively, dropping the bits. Each edge has
all differences and each state has degree two in that cycle.
Split the resulting graph into 2184 perfect matchings.
Use their literal reversals on the opposite steps. The remaining
steps also have even count and use the same cycle argument.

For several components take these inverse-closed unions as
types, using full lists with any inside contribution and
otherwise multiplicity three with the $d$ ternary coordinates.
\end{proof}

\subsection{The Baby Monster}

\begin{lemma}\label{all:packet}
In Lemma~\ref{all:arrows} suppose $\ell$ positions, $1\le\ell\le5$,
have a singleton formal colour each but 18 equal parts in each
position, with names preserved on inversion. Allow the partitions
to depend on physical pair and position. Name 17 parts ordinary
and one exceptional. Suppose along each path any three ordinary
parts have a list, as do two exceptional spokes with any ordinary
base. Then, provided the other positions and any central lift
can be filled on these lists, five and eight points admit fillings.
\end{lemma}
\begin{proof}
Set $D=18^\ell-17^\ell+1$, even. Use all assignments containing
an exception together with the fixed tuple of ordinary colour
one everywhere. These $D$ assignments are preserved as a set
under permutation and reversal, and the distinguished tuple
is fixed.

At five use the cyclic vertices with forward steps 1 and 2 as
the two outgoing spokes at each vertex. At eight take seven
cyclic vertices and infinity. Use the same spokes and another
pair consisting of step 3 and the spoke to infinity. Each pair
is a spoke once and a base at most once. The bases form the
cycle and, at eight, also the star to infinity.

On each such triangle use a multiplicity-two product list on
$R$, repeated $D/2$ times. Project a complete mapping of
$R\times C_2$ for even $\abs R$, or duplicate one on $R$ for
odd order. Split each two-regular graph on spoke columns into
two perfect matchings. Assign one tuple per matching on both
spokes in their common apex coordinates. Each pair is a spoke once,
so it determines the apex, and the tuple can be read on the physical
arrow even when that arrow permutes the positions. Each matching exhausts
both columns. On the base allocate distinct ordinary tuples
excluding the distinguished one per group element. Permutations of the
positions preserve the set of these tuples.

There remain $C=17^\ell-1$ copies per pair except $C-D$ on
bases. Only at eight with $\ell=1$ reserve a uniform design of
multiplicity six on $R$, which exists because $R$ is admitted, and
decrease $C$ by six. Set
$c=C/2,t=D/2$. At five take $(c-2t)/3$ copies of each triangle
with two cycle edges and $(c+t)/3$ of each other triangle.
At eight let $h=(c-t)/2,z=(c-h)/3$. Develop
$(\infty,0,1),(0,2,4),(0,3,6),(0,1,3)$ with multiplicities
$h,2z,z,h-z$. These give $2h$ at infinity and distance one,
$c$ elsewhere. For $\ell=1,\ldots,5$ the two counts at five
and the values $h,z$ at eight are respectively
\[
\begin{gathered}(2,3,2,1),\ (36,54,63,27),\ (512,972,998,486),\\
(6768,17496,15516,8748),\ (80072,314928,237536,157464).\end{gathered}
\]
Use a multiplicity-two list per triangle. Translate objects
as in Lemma~\ref{all:arrows}. Each physical arrow determines
the formal quotient and one translation per occurrence.
Thus at every such arrow all designated spoke assignments occur
once, and base allocations can be made after translation.
Distribute the remaining ordinary tuples bijectively among
the remaining occurrences.
\end{proof}

We need two lists of relations on objects. For offsets in cyclic
triangle directions, triples summing to zero give object triples
by common translation. Use independent products of lists and
Latin variation on unrestricted coordinates.

Within blocks of size $q^2$ take a two-dimensional space over
the field of order $q$, or a product of such spaces for field
orders multiplying to $q$. Colour by the sum of endpoint linear
readings in each factor. Each colour has degree $q$. When the
two directions at each vertex are independent in every factor,
any triple of colours admits a list. Choose one reading per edge
freely, solving for the other. This determines the vertices and
any two vertices recover all free choices. Thus equally large
colour subsets work by matching colours. For $q=17,19$ use the
sum of physical point numbers modulo eight as direction index
at both ends, numbering from zero. For $24$ use fields of orders
eight and three with the offset rule below. Names survive reversal.

To join sides of sizes $u<v$, reserve a relation of in- and
outdegree $u$ on the larger side. At each of the three possible
positions of a small vertex decompose the opposite reserved
relation into perfect matchings indexed by small objects. This
covers every cross pair and every reserved pair once per role.

\paragraph{The 3968055 objects.}
Use one trit and a core with sides of sizes $779\cdot24^2$ and
$2421\cdot19^2$, indexed by a cyclic block number and a vector.
On the small side activate the 114 offsets congruent to
$\pm1,\pm2,\pm3$ modulo 41. Use the three absolute residues
as distinct directions. Take rotations of $(1,2,-3)$ and their
negatives, lifting residues to sum zero and adding
$41(s,s,-2s)$ for $s$ modulo 19. On the remaining residues
use $(0,0,0)$ and the following triples and negatives, with
the same lifting and unrestricted vectors.
\[
\begin{array}{llll}
(4,4,-8)&(5,5,-10)&(6,6,-12)&(7,7,-14)\\
(8,8,-16)&(9,12,20)&(10,13,18)&(11,11,19)\\
(12,14,15)&(13,15,13)&(14,18,9)&(15,9,17)\\
(16,19,6)&(17,20,4)&(18,16,7)&(19,17,5)\\
(20,10,11)&&&
\end{array}
\]
On $[-k,k]$ use the list $x,y,-x-y$ with $y$ the cyclic shift
of $x$ by $k$. The sums run through both parities separately.
Add these lists for $k=5,6$ to $(600,830,991),(670,786,965)$
respectively. With rotations and negatives these give 144
distinct active offsets modulo 2421.

On active offsets use the first 17 colours as separate relations
with unrestricted trits. Each has degree
$3\cdot114\cdot24=3\cdot144\cdot19=8208$. Every prescribed
triple works by the colour construction. In the remainder the
unused active colours work the same way. On inactive offsets on
the large side keep $[-514,514]$ with unrestricted vectors, and
the six offsets from $(720,801,900)$ and its negative with
16 colours each. Use the interval list or rotations respectively.
The rest has degree $1242\cdot19^2+6\cdot3\cdot19=779\cdot24^2$
in the core, as required to join the sides. Thus the remainder
admits any consistent trit differences independently of the core.

\paragraph{The 2370830336 objects.}
Use sides $4\cdot17^2\cdot245955$ and $4\cdot19^2\cdot1444949$,
with two bits, vector and cyclic coordinate. The involution $*$
adds one fixed nonzero bit pair. On each cyclic alphabet choose
$E$ containing zero and closed under negation and doubling,
of sizes 77805 and 69615. For nonzero bit offsets on $E$ use
the first 17 colours as separate relations. Each has degree
$3\cdot77805\cdot17=3\cdot69615\cdot19=3968055$.
Use $(e,e,-2e)$, rotations of the three nonzero bit pairs
and the colour rule. Put those 17 colours at zero bit offset
on $E$ in a single relation $T$, using the same lists with
bit offsets zero. In the remainder $W$ bits are unrestricted.
Withdraw whole colours on the large side to join the sides,
keeping the numbers constant per doubling orbit up to sign.
Use $(e,e,-2e)$ with equally many colours on all three edges
for those left.

On nonzero pairs $\{e,-e\}$ the doubling orbit lengths to include
in $E$, with exponents denoting counts, are
$15516,7758^3,36^3,4$ on the small side and $30904,3863,40$
on the large. Withdraw one colour at zero and totals
$4,17,19,2,16,16,35$ across orbits of respective lengths
$154520,38630,30904,3863,40,5,4$.
The program \texttt{check.rb} verifies capacity at two colours
per orbit in $E$ and nineteen otherwise, and that $4\cdot19$
times one plus twice the weighted sum in parentheses,
$4\cdot19(1+2\sum l c_l)$, equals the small side size.
Toggling both output indices preserves all three constructions.
In $T$ one can instead suppress the toggled bit.

\begin{proposition}\label{all:b}
For $S=B$, $F_4(S),F_6(S)$ and $\mathcal R(S)$ hold.
\end{proposition}
\begin{proof}
Use $H=C_S(a)$ for a $2A$ transposition $a$ with
$\abs H=306129918735099415756800$. For $b=gag^{-1}$ use
the relations of \cite[p.~392]{vanbon} and the $B$ matrices
of \cite{orbital}.
\[
\begin{array}{c|rrrr}
 &F&X&U&V\\
ab&2B&2C&3A&4B\\
r&3968055&23113728&2370830336&11174042880\\
v_2(\abs H/r)&38&26&18&30
\end{array}
\]
All are self-paired. The faithful binary representation of
dimension 4370 bounds two-power orders in sections by 8192.
Thus the two-point stabilizers and their effective quotients
after division by at most four admit complete mappings.

At four and six use shifts generated by $a$ with kernels of
order two for $F,X$ and trivial for $U,V$. The matrices give
self-product seeds for $F,U$, so apply Lemma~\ref{all:biset}.
For $X,V$ put $r=23113728,s=11174042880$. Permute the $X$
targets by a single ordered orbital of relative type $V$
(valency 16707600 for that relation), using regular bipartite
matching. On the $s/2$ target pairs under $a$ in $V$ take
$r/2$ transitions from a perfect matching for relative type
$X$, which exists by positive valency 18942336 and transitivity.
Complete the permutation with relative type $V$ by Hall, since
$9198053712/2-r/2>(s/2-r/2)/2$ bounds the remaining minimum
degree from below by more than half the side size.

Use the matching operations of Lemma~\ref{all:exchange} with
pairs in place of triples and no reversal requirement. For every
two $X$ transitions take one of the $s/2$ base matchings of $V$,
contract to the state pairs of the spokes and split the resulting
two-regular graph. The transitions are simultaneous translates
by the single orbital choice. Conversely lift the $r$ matchings
of $X$ in twos to $r/2$ full state matchings. Use these on the
designated $V$ transitions and the remaining $V$ matchings on
the others. This exhausts both projections and the base cells.
Apply Lemma~\ref{all:four} with $J=H$.

For the residual jobs on $U$ use $w=ab$, $P=C_S(a,b)$ of
order 129123503308800. As for $Fi_{23}$ write the labels as
$h_i p w h_j^{-1}$ with $h_{i^*}=h_i a$. Inversion exchanges
and toggles both indices and inverts $p$. Composition toggles
both output indices. Use the 2370830336 objects above.

On $V$ put $t=(ab)^2$. Then $at=bab$ is a transposition, so
the orbit length of $t$ is one of the two commuting subdegrees.
Only 3968055 divides the $V$ subdegree, so $t$ is $2B$.
Fix such $t$ with $H_0=C_H(t)$. In $C_S(t)$ of order
354883595661213696000 \cite[$B$, $2B$ centralizer]{atlas}
the orbit of $a$ has size 4600 and consists precisely of
transpositions $c$ with $ct$ another transposition by
transitivity on $F$ pairs.
There are 2816 neighbours $b$ above $t$, transitive under $H_0$
and in that orbit since $bt=aba$. Write $D$ for the local
$H_0$ double coset. A label $g$ has objects $(agag^{-1})^2$
and $(ag^{-1}ag)^2$, conjugate by $g$. Removing fixed transports
in $H$ gives exactly $D$, and restoring them works for arbitrary
object pairs. The graph on 4600 vertices of degree 2816 gives a
triangle by $2\cdot2816>4600$. Its two-point stabilizer is the
one from $V$. Thus $D$ has a full list by local matching and
a list of free four-element cells by Lemma~\ref{all:biset}
with trivial kernels. Use the 3968055 objects above.

The 17 ordinary relations over $U,V$ have part sizes respectively
$\abs H\cdot3968055$ and $\abs H\cdot23113728$, since
$8208\cdot2816=23113728$. Three ordinary parts admit lists
by the object constructions, using complete mappings of $P$ or
lists on $D$. Add $F$ to the first family and $X$ to the second
as eighteenth part. For two such exceptional spokes permute their
targets by an orbital of relative type $U$ or $V$ respectively,
available by valencies 2097152 and 16707600. For fixed relative
$y$ write ordinary base labels $byc^{-1}$ for $b,c\in H$. The
allowed ordered target and inverse-target graph has degree the
exceptional subdegree, replacing each $V$ object by 2816 targets.
Split it into perfect matchings. Within each allowed pair
use a complete mapping of the two-point stabilizer to choose
$b,c$ bijectively in their cosets covering the labels once.
This gives one full matching on $H$ per spoke transition.
For representatives $u,v$ with $u^{-1}v=y$ use $ub^{-1},vc^{-1}$.

Use these two families as separate types in Lemma~\ref{all:packet}.
Other types are $H$ with actual labels, $T,W$ with colour $p$
and the $V$ remainder with trit differences. When neither family
occurs, the formal order supplies six except for the lone $V$
remainder with $K=1$. The outer group is trivial and $\abs Z\le2$.

To apply Lemma~\ref{all:shift} one path suffices. With two
exceptional spokes use $a$ at their apex. With three ordinary
parts fix a row of the object list first, retaining the entire
local fibres. Use $a$ on $V$ or an involution of $P$ conjugated
by the endpoint $h_i$ on $U$, unchanged under the toggle since
$a$ centralizes $P$. The $V$ remainder also permits $a$, as
does $W$ with fixed $p$ since toggling either index preserves
$W$ and $p$.

For patterns entirely of $H,T$ form the actual groupoid of
preimage arrows using $H,P$ respectively before expansion,
retaining the permutation over $K$ and $Z$ only once. This is
closed under products and inverses. Its loop group has admitted
factors and the order with cyclic object factor supplies six.
In $T$ suppress the toggled bit and take the object lists on
the remaining coordinates. The two common values of the
suppressed bit correspond to $w^\epsilon$, $\epsilon=\pm1$,
since $awa=w^{-1}$. Use the same sign on the two inputs and
its negative on the output, in both ways.

Use the unique order-three lift in each perfect component.
An arrow over $p$ transports this lift to the corresponding
one at its target since $P$ centralizes $w$ and order determines
the lift. For the products of chosen signed lifts $W_i,W_j$
along the paths this gives $gW_jg^{-1}=W_i$, so
$(W_i g)(W_j h)=W_i^{-1}gh$. Apply fixed lifts of endpoint
transport tuples afterwards. Downstairs the indices and signs
recover the expansion data uniquely. For fixed expansion data
these changes biject the single full central fibre.

In the odd case use the trit design at five. At eight first
fill four points on $D$ alone. With trivial centre use its
free four-element cell list and Lemma~\ref{all:four} for four.
With a central involution copy the same full list on $D$
in increasing directions on all faces, fixing reference lifts
independent of face. In each component the lift discrepancies
cancel in pairs across 12 and 34 as for $Fi_{23}$, and the
edge count is even. Parity correction assigns opposite lift bits
with the requisite face sums. Only now expand each local row
using its own physical face's object list with all three trits
equal, taking all three values. Fixed lifted transports cancel
in the middle. Each edge recovers its local label from its
object pair, so varying palettes between faces causes no loss.
Use these fillings on the two zero parts of \texttt{tri.rows}.
\end{proof}

\subsection{The Monster}
\begin{proposition}\label{all:m}
For $S=M$, $F_4(S),F_6(S)$ and $\mathcal R(S)$ hold.
\end{proposition}
\begin{proof}
Use $H=C_S(a)=2.B$ for a $2A$ involution. The multiplier and
outer group are trivial. Use \cite[Section~3, Table~1]{breuerM}
for the class of $ab$ with $b=gag^{-1}$ and the pair stabilizer,
and \cite{orbital} at $M/2.B$ for adjacency.
\[
\begin{array}{c|rl}
ab&r&\text{stabilizer}\\\hline
2A&27143910000&2^2.{}^2E_6(2)\\
2B&11707448673375&2^{2+22}.Co_2\\
3A&2031941058560000&Fi_{23}\\
3C&91569524834304000&Th\\
4A&1102935324621312000&2^{1+22}.McL\\
4B&1254793905192960000&2.F_4(2)\\
5A&30434513446055706624&HN\\
6A&64353605265653760000&2.Fi_{22}
\end{array}
\]
All have positive self-intersection and are self-paired.
At four and six use the involution argument of $Co_1$, with
$q=2$ on the first two rows and one elsewhere. Both $m,b$
of Lemma~\ref{all:biset} are even except $m$ on $2B$. There
the effective quotient still maps onto $Co_2$, sufficient for
a complete mapping. Apply Lemma~\ref{all:four}.

For the residual part $2A$, pair targets as $\{b,ab\}$, giving
$27143910000/2$ objects. Each pair in the triangle $a,b,ab$
has the same stabilizer $P$. All six permutations are realized
since any such ordered pair can be transported to any other
and determines the third vertex by multiplication. After removing
endpoint transports the label and its inverse both move $a$
within this triangle, so the reduced labels are exactly the
four permutations moving $a$ with arbitrary kernel in $P$.
Write these permutations $t^ic t^j$ for a three-cycle $c$ and
the transposition $t$ fixing $a$. Matched middle bit $j$ gives
output indices $(i+1,k+1)$ since $c^2=tct$. Use $k=i+j$
modulo two and lift each product by a complete mapping of $P$.
For $3C$ use the $U$ construction of $B$ with formal colour
group $Th$ and no formal objects.

For $4A,6A$ take the central involution $t$ of $\langle ab\rangle$.
Both $at,bt$ are transpositions by dihedral conjugacy. The
possible $t$ correspond via $at$ to one of the two commuting
suborbits. Divisibility of the subdegree forces respectively
$2B,2A$ for $t$. Use these $t$ as objects as for $V$ in $B$.
With $J=C_S(t)$ the orbit of $a$ comprises precisely the
transpositions $x$ with $xt$ also a transposition by transitivity
on commuting pairs. Targets giving $t$ form a single $C_H(t)$
orbit by equivariance. The local stabilizer is unchanged since
a pair fixes $t$. We prove that this local graph contains a
triangle in each case.

For $4A$ there are 196560 vertices and degree $k=94208$.
If triangle free, each component has at least $2k$ vertices by
considering adjacent neighbourhoods. Thus the graph is connected.
A shortest odd cycle would be chordless of length $l\ge5$.
An outside vertex with three or more neighbours on it gives
cyclic gaps at least two, some odd gap at most $l-4$, hence
a shorter odd cycle. Counting incidences gives
$lk\le2\cdot196560$, impossible. Thus the graph would be bipartite.

Now $J$ has normal extraspecial $Q$ with centre generated by $t$
and quotient $Co_1$. The image of $C_H(t)$ has index at most
196560 and is proper by order. The maximal subgroup list
\cite[$Co_1$]{atlas} forces $Co_2$ of index 98280 since this
simple group has no index-two subgroup. Thus $a$ is in $Q$ by
centrality in $C_H(t)$. Its $Q$-conjugates lie in $\{a,at\}$.
These vertices share a neighbour since $ab$ and $abt$ are
inverse here. Thus $Q$ preserves the two sides and the side
action factors through the simple $Co_1$, contradicting
transitivity.

For $6A$, $J=2.B$ acts through the simple $B$ on
$N=27143910000$ vertices with degree $k=2370830336$.
Every faithful complex representation of $B$ has dimension at
least 2048. Indeed use the extraspecial subgroup of order $2^{23}$
in \cite[$B$, $2^{1+22}.Co_2$]{atlas}. Its central involution
$z$ has a nonzero negative eigenspace. Every noncentral $q$
is conjugate within this subgroup to $qz$, so has zero trace
there.
With an invariant inner product the $2^{22}$ matrices
representing cosets modulo the centre are pairwise orthogonal
in the trace inner product, proving the bound. Every nonzero
eigenspace of the adjacency matrix $A$ on the orthogonal
complement of constants is faithful by transitivity and simplicity.
Since $\operatorname{tr}(A^2)=Nk$, the corresponding eigenvalues
have absolute value at most $\sqrt{Nk/2048}$. Hence
\[
\operatorname{tr}(A^3)\ge k^3-Nk\sqrt{Nk/2048}>0
\]
by $2048k^3>N^3$. This gives a triangle.

Both local seeds give full lists by local matching since the
pair stabilizers have noncyclic Sylow two. At $6A$ use the
objects directly. At $4A$ use trit differences on equal thirds
of the objects. For the zero part the local shifts generated
by $a$ have trivial kernels since the targets do not commute
with $a$. Use Lemmas~\ref{all:biset} and~\ref{all:four} with
$m=94208/2$ in the former and Latin variation within one
third at a time.

Pair $2B$ with $3A$ and $4B$ with $5A$, the first relation
exceptional in each pair. The valencies of the second on the
first are 9646899200 and 398320810992599040. Thus permutations
of exceptional targets exist as in $B$. Write $w=ab$ for
the second relation, of order three or five, and $P=C_S(a,b)$.
An $h\in H$ conjugates $w$ to $w^2$ by transitivity on $aw,aw^2$,
using inversion at three and uniqueness of the order-five relation
at five. It normalizes $P=C_H(w)$ and has order two or four
modulo $P$, with halfway power $a$ there.

Use $h_i u w h_j^{-1}$ for $u\in P$, with $h_i$ representing
$H/P$. Indeed $H\cap wHw^{-1}=P$ since $a,waw^{-1}$ generate
the dihedral group and their product is $w^{-2}$. Right action
by $h$ defines $\sigma$ on indices. Inversion swaps indices and
applies its halfway power to both. Matched products apply $\sigma$
to both output indices since $w^2=hwh^{-1}$. Complete mappings
of $P$ give lists at fixed indices, since reparametrization of
the output by $h$ and changed representatives is bijective.
At three take $h=a$ with paired representatives, retaining
literal product colours on the unused part.

As in $B$, 17 relations on these indices, each of degree the
exceptional subdegree, give the ordinary parts. Their lists
tolerate simultaneous $\sigma$ and their names survive inversion.
For exceptional spokes use the same perfect matching decomposition
on the allowed index pairs and complete mapping of $P$ within
each pair. Here are the relations, writing $\omega$ for a
generator of $\F_4^\times$.

For $3A$ use
$\F_4^{12}\times\F_{25}^2$ and a free coordinate of size
$7\cdot19\cdot31\cdot47$. Let $\sigma$ translate by a nonzero
first vector. On the nonzero vectors $E$ of 805545 lines
through zero use 17 of the 25 sum colours of the second plane,
with directions indexed by physical pairs as in $B$. Degree
is $3\cdot805545\cdot25\cdot7\cdot19\cdot31\cdot47$.
The differences $(u,\omega u,\omega^2u)$ exhaust $E$ on each
edge. The eight other colours work likewise and the complement
of $E$ takes unrestricted plane coordinates. Keep $Fi_{23}$ as
formal colour on this remainder.

For $5A$ use
$C_6\times\F_4^6\times C_{1547}\times\F_2^2\times\F_9^2$
and a free coordinate of size $f=2^{13}\cdot9\cdot23\cdot31\cdot47$,
with $\sigma$ in four-cycles there. On the second and third
coordinates take the nonzero vectors of 1013 lines with all
residues and of one more line with 389 residues. The latter
are zero and the pairs up to sign in seven doubling orbits of
length 24, one of length 12, one of length six and two of
length four. This gives $\abs E=4702500$. Use
$(u,z),(\omega u,z),(\omega^2u,-2z)$ on $E$ and on its
complement. On $E$ use 17 of the 18 plane sum colours with
three distinct directions in each plane assigned to the three
nonzero vectors on each line. Reversal preserves the vector
and every vertex sees distinct directions. Each degree is
$6\cdot4702500\cdot18f$. Use the last colour and the unrestricted
complement with formal $C_6$ difference, translating all three
first coordinates together.

Use Lemma~\ref{all:packet} whenever a family occurs. Otherwise
the contributions from $H$, the objects for $2A,6A$, and the
colours above supply six in the formal order except at $K=1$
with only $4A$. There use the trit design at five and
\texttt{tri.rows} with the two zero fillings at eight.
\end{proof}

%% file: generalized-hall-paige-all-groups-v1.1.0/computations.tex
\section{What the computations check}\label{all:comp}
Many finite steps above are checked by computer. The programs are written in C++ and Ruby and are kept with their certificates in the release repository. They work with exact integers, permutations and matrices over the fields of orders two and eleven. Where the proof uses an explicit list of double cosets, a program checks that the cosets listed are distinct, that each product claimed is a product of actual group elements, and that the list runs once through the required set in every role. Other programs find the witnesses named in the proofs, establish the support of a relation, or check arithmetic on published counts. How a list was found plays no part in the proof. A run of every check takes about six minutes on a laptop.

\begin{center}\small
\begin{tabular}{@{}p{0.21\textwidth}p{0.72\textwidth}@{}}
\toprule
Groups&What is computed\\\midrule
$M_{11}$, $M_{12}$, $M_{22}$, $M_{23}$, $M_{24}$, $J_1$, $J_2$, $HS$&the double cosets, their products and the lists, from permutations on at most $266$ points; $J_1$ is also handled as a group of $7\times7$ matrices over the field of order eleven, and the two models are matched\\
$J_3$, $McL$, $He$, $Ru$, $Co_3$, $Suz$&the same, together with stabilizers, orbit representatives and the readings used to divide repeated occurrences\\
$O'N$, $Fi_{22}$, $Co_2$, $HN$&the partition of the group into orbits of double cosets, the images of the stabilizers, and the lists, or the seeds and actions from which the proofs derive the remaining lists\\
$Fi_{23}$, $Co_1$, $Fi_{24}'$, $J_4$, $Th$&the orbits of a point stabilizer or the pairs of points used, with the witnesses named in the proofs: adjacent points, interchanges, and elements that bound the size of a component\\
$Ly$, $B$, $M$&integer identities for the published collapsed adjacency matrices, and the counts in the index constructions. No element of these groups is computed\\
\bottomrule
\end{tabular}
\end{center}

The proofs and the programs rely on published data, which the programs do not prove: generators and words for subgroups from \cite{atlasrep}, orders, multipliers, outer automorphism groups and maximal subgroups from \cite{atlas}, collapsed adjacency matrices from \cite{orbital}, and the tables of \cite{bray}, \cite{ctbl}, \cite{breuerM} and \cite{vanbon} cited in the proofs. The programs themselves read $70$ files from \cite{atlasrep} and the database \cite{orbital}, and first compare the length and digest of each file with the recorded values. This does not show that the matrices in a file generate the group named, which is taken from the source.

A second set of short programs, written in Python from the tables in this paper and not from the programs above, checks sizes. For each of the $26$ groups the listed sizes add up to the stated order of the group or degree of its action. For $B$ and $M$ these programs also rebuild the lists of offsets that the proofs give explicitly, check the numbers of orbits available for the others, and check the degrees of the relations and the multiplicities in Lemma~\ref{all:packet}. They do not check that the double cosets are distinct, or any product.